\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\ip}[2]{\langle #1, #2 \rangle}
\newcommand{\norm}[1]{\|#1\|}
\newcommand{\rev}{\operatorname{rev}}

\newcommand{\cl}{\operatorname{cl}}

\title{Quantitative Borsuk Partitions in Dimensions Six and Eight via Contact-Point Covariance}

\author{Samuil Petkov\thanks{Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France. ORCID: \href{https://orcid.org/0009-0009-9889-253X}{0009-0009-9889-253X}. Email: \texttt{samuil.petkov@phys.ens.psl.eu}.}}

\date{December 14, 2026}

\begin{document}

\maketitle

\begin{abstract}
Let $b(d)$ be the least integer such that every bounded subset of $\R^d$ of positive diameter $D$ can be partitioned into at most $b(d)$ sets of strictly smaller diameter. We prove that
\[
b(6) \le 27 \qquad \text{and} \qquad b(8) \le 79,
\]
with squared diameter at most $\frac{9999}{10000}D^2$ for every part. The two-contact construction of NerimoZ~\cite{NerimoZ2026} gives smaller counts, $19$ and $47$, with a uniform contraction whose numerical value is unspecified. Here we give an explicit factor for the construction with one upper piece. After scaling the diameter to one, we cut a translated Lassak lens at a height for which the full upper cap can have diameter greater than one. The points of the given set in that cap still form a single part of smaller diameter. For circumradii close to Jung's bound we prove this by a weighted-product inequality for the Carath\'eodory contacts of the minimum enclosing ball, using the second-moment inequality of Arman, Bondarenko, Prymak, and Radchenko and the residual trace estimate of Chalmers. For the lower layer we use the normal cones of $W_5(67/32)$ ($26$ cones on $S^4$, $\mu = 9/100$) and $W_7(59/25)$ ($78$ cones on $S^6$, $\mu = 61/1000$), retaining Tanaka's parameter in the latter case. We certify the angular bounds by $81$ and $225$ integer bilinear inequalities, respectively. Both covering theorems are formalized in Lean~4 and were replayed under Lean~4.33.1. A separate Python script checks the finite arithmetic, including $42$ radius intervals in dimensions $5$ through $9$.
\end{abstract}


\section{Introduction}

In 1933 Borsuk~\cite{Borsuk1933} asked whether $d+1$ parts suffice to partition every bounded subset of $\R^d$ of positive diameter into sets of strictly smaller diameter. If $b(d)$ denotes the least uniform bound on the number of nonempty parts, the conjecture reads $b(d) = d+1$. It holds for $d \le 3$. In dimension three see the announcement by Perkal~\cite{Perkal1947}, the proof of Eggleston~\cite{Eggleston1955} and the short proof of Gr\"unbaum~\cite{Grunbaum1957}. Kahn and Kalai~\cite{KahnKalai1993} disproved it in all sufficiently large dimensions. Subsequent finite counterexamples include two-distance sets in dimension $65$ due to Bondarenko~\cite{Bondarenko2014} and in dimension $64$ due to Jenrich and Brouwer~\cite{JenrichBrouwer2014}, and a set in dimension $63$ with $321$ points due to Grinsztajn~\cite{Grinsztajn2026}. A compact projective set of trace-one symmetric $4 \times 4$ matrices gives a counterexample in dimension $9$, formalized in Lean~4~\cite{BorsukNine2026}. The question remains open for $d \in \{4,5,6,7,8\}$.

Lassak~\cite{Lassak1982} used one contact point of the minimum enclosing ball to place the set in a lens. His construction gives $b(d) \le 2^{d-1}+1$ for $d \ge 1$, in particular $b(6) \le 33$ and $b(8) \le 129$. In dimension four, Tolmachev and Voronov~\cite{TolmachevVoronov2026} proved $b(4) \le 8$. Arman, Bondarenko, Prymak, and Radchenko~\cite{ArmanEtAl2026} proved $b(4) \le 7$ using a weighted second-moment inequality for contact points. Tolmachev~\cite{Tolmachev2026} used weighted normal cones to partition spheres and obtained $b(4) \le 6$, $b(5) \le 12$, $b(6) \le 31$, $b(7) \le 45$, $b(8) \le 89$, and $b(9) \le 157$. Independently, Chalmers~\cite{Chalmers2026} proved $b(4) \le 6$ and formalized the proof in Lean~4. His argument uses the trace of the residual contact covariance matrix when the circumradius is large. Tanaka~\cite{Tanaka2026} subsequently reported Pullagurla's bound $b(6) \le 28$~\cite{Pullagurla2026} and proved $b(8) \le 86$ with squared-diameter factor $599{,}677/600{,}000$ in a formalized construction~\cite{Tanaka2026}.

In a preprint dated 13 December 2026, NerimoZ~\cite{NerimoZ2026} uses two contacts and a cover in codimension two to obtain $b(5)\le 11$, $b(6)\le 19$, $b(7)\le 35$ and $b(8)\le 47$. For each of these counts the diameter contracts by a uniform factor strictly below one, with no numerical value specified. We ask how much contraction one can certify directly from the contact covariance and a cover in codimension one. In dimension eight we use fewer parts than Tanaka, with a weaker bound on their squared diameter.

For a fixed radius, lowering the cut shortens the lower layer but widens the upper cap. How far can we lower the cut while keeping a single upper piece? Tolmachev~\cite[Section~5.3]{Tolmachev2026} used one upper piece and $30$ or $88$ lower regions in dimensions six and eight, respectively ($1 + 30 = 31$ and $1 + 88 = 89$). In dimension eight Tanaka~\cite{Tanaka2026} used $78$ lower regions from $W_7(59/25)$ and split the upper cap into $8$ regular-simplex regions ($8 + 78 = 86$).

Normalize the diameter to one. Near Jung's radius $R_d = \sqrt{\frac{d}{2(d+1)}}$, the diameter estimate for the cap of the full Lassak lens $L_R = \overline{B}(0, R) \cap \overline{B}(Re_d, 1)$ does not give a single upper piece at the cut heights needed for $26$ or $78$ lower cones. For a given set $K$ we need only bound distances between its points in the cap. Each such point lies within unit distance of every contact of the minimum enclosing ball. For small circumradius $r$ of $\cl(K)$, the full cap is already small enough. For $r$ close to $R_d$, we combine these constraints at the Carath\'eodory contacts on $\partial B(0,r)$ with the covariance and residual trace bounds of~\cite{ArmanEtAl2026,Chalmers2026}. The resulting weighted-product inequality gives a single upper piece in both dimensions. We thus obtain $1 + 78 = 79$ parts in dimension eight and $1 + 26 = 27$ in dimension six.

\begin{theorem}[$b(8) \le 79$]\label{thm:b8}
For every real $D > 0$ and every subset $K \subseteq \R^8$ satisfying $\norm{x - y}^2 \le D^2$ for all $x, y \in K$, there exist $79$ subsets $K_1, \dots, K_{79} \subseteq \R^8$ such that $K \subseteq \bigcup_{a=1}^{79} K_a$ and
\[
\norm{x - y}^2 \le \frac{9999}{10000} D^2 \qquad \text{for all } a \in \{1, \dots, 79\} \text{ and all } x, y \in K_a.
\]
In particular, $b(8) \le 79$.
\end{theorem}

\begin{theorem}[$b(6) \le 27$]\label{thm:b6}
For every real $D > 0$ and every subset $K \subseteq \R^6$ satisfying $\norm{x - y}^2 \le D^2$ for all $x, y \in K$, there exist $27$ subsets $K_1, \dots, K_{27} \subseteq \R^6$ such that $K \subseteq \bigcup_{a=1}^{27} K_a$ and
\[
\norm{x - y}^2 \le \frac{9999}{10000} D^2 \qquad \text{for all } a \in \{1, \dots, 27\} \text{ and all } x, y \in K_a.
\]
In particular, $b(6) \le 27$.
\end{theorem}

Given a cover $\{K_a\}_{a=1}^N$ of $K$, assign each point to the first set containing it, so that $A_a := (K \cap K_a) \setminus \bigcup_{b < a} K_b$. The nonempty sets form a partition into at most $N$ parts. Each inclusion $A_a \subseteq K_a$ preserves the diameter bound. Both theorems give the contraction factor $\sqrt{9999/10000} < 0.99995$ without any compactness, convexity, or inscribed-ball assumption on $K$.

The upper-cap estimate uses all the contacts. For the lower layer it suffices to keep one contact and control the angles between horizontal projections.
\begin{enumerate}
\item In Section~\ref{sec:contact} we construct the minimum enclosing ball of $\cl(K)$ and use a Carath\'eodory reduction~\cite{Caratheodory1911} to express its center as a convex combination of contacts. This avoids Hahn--Banach separation. A Householder reflection~\cite{Householder1958} sends a contact of maximal weight to $re_d$.
\item In Section~\ref{sec:covariance} we extend the covariance inequality of Arman et al.~\cite{ArmanEtAl2026} and the residual trace estimate of Chalmers~\cite{Chalmers2026} to finite contact systems in $\R^d$. We recover Jung's theorem~\cite{Jung1901} and derive the weighted-product estimate for the upper cap.
\item Section~\ref{sec:cones} gives a rank-one bilinear certificate for $W_7(59/25)$ at Tanaka's parameter~\cite{Tanaka2026} and an $81$-entry certificate for $W_5(67/32)$ at $\mu = 9/100$. We also bound the cross cones and estimate the diameter of the lower layer without differentiation.
\item In Section~\ref{sec:proofs} we prove Theorems~\ref{thm:b8} and~\ref{thm:b6} by splitting the range of the circumradius into two intervals for $d=8$ and three for $d=6$. We give the rational margins for each cap.
\item Section~\ref{sec:lean} describes the Lean~4.32.0 proofs, their replay under Lean~4.33.1, the SHA-256 module manifest, and the Python verifier \texttt{anc/\allowbreak certify\_exact\_b6\_and\_b8.py}.
\item In Section~\ref{sec:outlook} we refine Theorem~\ref{thm:cov_cap} on individual radius intervals. We obtain sufficient angular tolerances for dimensions $5$ through $9$ at gap $10^{-6}$ by checking $42$ intervals in all.
\end{enumerate}

\medskip
\noindent\textbf{Notation.}
Throughout, $\R^d$ carries the standard inner product $\ip{x}{y} = \sum_{k=1}^d x_k y_k$ and squared Euclidean norm $\norm{x}^2 = \ip{x}{x}$. We write $e_1, \dots, e_d$ for the standard basis of $\R^d$, $\overline{B}(c, r) = \{x \in \R^d : \norm{x - c}^2 \le r^2\}$ for the closed Euclidean ball, and $\norm{x}_\infty = \max_{1 \le k \le d} |x_k|$ for the $\ell_\infty$ norm. For $x \in \R^{k+1}$, we write $x' = (x_1, \dots, x_k) \in \R^k$ for its horizontal projection onto the first $k$ coordinates, so $\norm{x}^2 = \norm{x'}^2 + x_{k+1}^2$.

\section{Minimum Enclosing Ball and Aligned Contact Systems}\label{sec:contact}

Let $K \subseteq \R^d$ be nonempty and of diameter at most $1$. We take the minimum enclosing ball of $\cl(K)$ to ensure that the ball has contacts even when $K$ is not closed. We choose coordinates so that a contact of maximal weight lies on the last coordinate axis.

\begin{lemma}[Linear dependence and Carath\'eodory drop-one-point]\label{lem:caratheodory}
\leavevmode
\begin{enumerate}
\item[(a)] For every integer $n \ge 0$ and any vectors $v_1, \dots, v_{n+1} \in \R^n$, there exist scalars $c_1, \dots, c_{n+1} \in \R$, not all zero, such that $\sum_{i=1}^{n+1} c_i v_i = 0$.
\item[(b)] Let $S \subseteq \R^d$. For any $u_1, \dots, u_{d+2} \in S$ and nonnegative weights $w_1, \dots, w_{d+2} \ge 0$ with $\sum_{i=1}^{d+2} w_i = 1$, there exist $u'_1, \dots, u'_{d+1} \in S$ and weights $w'_1, \dots, w'_{d+1} \ge 0$ with $\sum_{i=1}^{d+1} w'_i = 1$ such that $\sum_{i=1}^{d+1} w'_i u'_i = \sum_{i=1}^{d+2} w_i u_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We argue by induction on $n$. For $n = 0$, take $c_1 = 1$. For the step from $n$ to $n+1$, let $v_1, \dots, v_{n+2} \in \R^{n+1}$. If the last coordinate $v_{i, n+1}$ vanishes for all $i$, apply the induction hypothesis to the first $n$ coordinates of $v_1, \dots, v_{n+1}$ and set $c_{n+2} = 0$. Otherwise choose $j$ with $v_{j, n+1} \neq 0$. Eliminate the $(n+1)$-st coordinate by setting $v'_i := \pi_n(v_i - \frac{v_{i,n+1}}{v_{j,n+1}} v_j) \in \R^n$ for $i \neq j$, where $\pi_n$ projects onto the first $n$ coordinates. Apply the induction hypothesis to these vectors to obtain a nontrivial relation with coefficients $\{c_i\}_{i \neq j}$. Set $c_j := -\frac{1}{v_{j, n+1}} \sum_{i \neq j} c_i v_{i, n+1}$. Then $\sum_{i=1}^{n+2} c_i v_i = 0$ and some $c_i \neq 0$.

(b) Lift each $u_i$ to $v_i := (u_i, 1) \in \R^{d+1}$. By~(a), there exist scalars $c_1, \dots, c_{d+2}$, not all zero, such that $\sum_{i=1}^{d+2} c_i = 0$ and $\sum_{i=1}^{d+2} c_i u_i = 0$. Since $\sum_i c_i = 0$ and $c \neq 0$, the index set $P := \{i : c_i > 0\}$ is nonempty. Choose $j \in P$ minimizing $w_i / c_i$, set $t := w_j / c_j \ge 0$, and define $\tilde{w}_i := w_i - t c_i$. For $i \in P$, $t \le w_i / c_i$ gives $\tilde{w}_i \ge 0$. For $i \notin P$, $c_i \le 0$ and $t \ge 0$ give $\tilde{w}_i \ge w_i \ge 0$. By construction $\tilde{w}_j = 0$, $\sum_i \tilde{w}_i = \sum_i w_i - t \sum_i c_i = 1$, and $\sum_i \tilde{w}_i u_i = \sum_i w_i u_i - t \sum_i c_i u_i = \sum_i w_i u_i$. Dropping index $j$ yields the desired $(d+1)$-point convex combination.
\end{proof}

\begin{proposition}[Existence of the minimum enclosing ball]\label{prop:meb}
Let $d \ge 1$ and let $K \subseteq \R^d$ be nonempty with $\norm{x - y}^2 \le 1$ for all $x, y \in K$. Set $K' := \cl(K)$. Then $K'$ is compact, $\norm{x - y}^2 \le 1$ for all $x, y \in K'$, and there exist $c^* \in \R^d$ and $r \in [0, 1]$ with the following properties.
\begin{enumerate}
\item[(i)] $\norm{x - c^*}^2 \le r^2$ for all $x \in K'$, with equality for at least one $x \in K'$.
\item[(ii)] For every $c \in \R^d$, there exists $x \in K'$ with $\norm{x - c}^2 \ge r^2$.
\end{enumerate}
\end{proposition}

\begin{proof}
Fix $x_0 \in K$. For every $x \in K$, $\norm{x - x_0}_\infty \le \norm{x - x_0} \le 1$, so $K' \subseteq \{x : \norm{x - x_0}_\infty \le 1\}$ is closed and bounded, hence compact. Since $(x, y) \mapsto \norm{x - y}^2$ is continuous and $K \times K$ is dense in $K' \times K'$, we have $\norm{x - y}^2 \le 1$ on $K' \times K'$.

For each $c \in \R^d$, define $R^2(c) := \sup_{x \in K'} \norm{x - c}^2$. Since $K'$ is compact, the supremum is attained at some $x_c \in K'$. To prove continuity, fix $c \in \R^d$, set $M := 2d(\norm{c - x_0}_\infty + 2) + d$, and let $c' \in \R^d$ satisfy $\norm{c' - c}_\infty < 1$. For any $x \in K'$ and any coordinate $k$, we have $|x_k - c_k| \le \norm{x - x_0}_\infty + \norm{c - x_0}_\infty \le \norm{c - x_0}_\infty + 1$ and $(c_k - c'_k)^2 \le \norm{c' - c}_\infty$, so
\begin{align*}
\bigl|\norm{x - c'}^2 - \norm{x - c}^2\bigr|
&= \Bigl|\sum_{k=1}^d \bigl(2(x_k - c_k)(c_k - c'_k) + (c_k - c'_k)^2\bigr)\Bigr| \\
&\le \sum_{k=1}^d \bigl(2(\norm{c - x_0}_\infty + 2)\norm{c' - c}_\infty + \norm{c' - c}_\infty\bigr) = M\norm{c' - c}_\infty.
\end{align*}
Evaluating at the maximizers $x_{c'}$ and $x_c$ gives $|R^2(c') - R^2(c)| \le M\norm{c' - c}_\infty$, proving continuity of $R^2$.

Minimize $R^2$ over the compact box $B_3 := \{c \in \R^d : \norm{c - x_0}_\infty \le 3\}$ to obtain $c^* \in B_3$. Since $x_0 \in B_3$ and $R^2(x_0) \le 1$, we have $R^2(c^*) \le 1$. If $c \notin B_3$, then $|x_{0,k} - c_k| > 3$ for some $k$, so $R^2(c) \ge \norm{x_0 - c}^2 > 9 > 1 \ge R^2(c^*)$. Thus $c^*$ minimizes $R^2$ globally on $\R^d$. With $r := \sqrt{R^2(c^*)} \in [0, 1]$, properties~(i) and~(ii) follow.
\end{proof}

\begin{proposition}[Origin in the contact convex hull]\label{prop:contact_hull}
Under the hypotheses and conclusion of Proposition~\ref{prop:meb}, define the shifted contact set $S := \{u \in \R^d : u + c^* \in K' \text{ and } \norm{u}^2 = r^2\}$. Then there exist $u_1^*, \dots, u_{d+1}^* \in S$ and weights $w_1^*, \dots, w_{d+1}^* \ge 0$ with $\sum_{i=1}^{d+1} w_i^* = 1$ and $\sum_{i=1}^{d+1} w_i^* u_i^* = 0$.
\end{proposition}

\begin{proof}
The contact set $S$ is compact as a closed subset of a translate of $K'$, and nonempty by Proposition~\ref{prop:meb}(i). We minimize the distance from the origin to a convex combination of contacts. Let $\Delta_{d+1} := \{w \in \R_{\ge 0}^{d+1} : \sum_{i=1}^{d+1} w_i = 1\}$. The continuous function $\Phi(w, u) := \norm{\sum_{i=1}^{d+1} w_i u_i}^2$ attains its minimum on the compact product $\Delta_{d+1} \times S^{d+1}$ at some $(w^*, u^*)$. Set $v := \sum_{i=1}^{d+1} w_i^* u_i^*$ and $\delta := \norm{v}^2$.

Suppose for contradiction that $\delta > 0$. We first show that $\ip{v}{u} \ge \delta$ for every $u \in S$. Indeed, if $\ip{v}{u} < \delta$ for some $u \in S$, set $z := u - v$, so $\ip{v}{z} = \ip{v}{u} - \delta < 0$, and let $t := \min\bigl(1, \frac{-\ip{v}{z}}{\norm{z}^2 + 1}\bigr) \in (0, 1]$. The convex combination $(1-t)v + tu = v + tz$ of $d+2$ points in $S$ can be rewritten via Lemma~\ref{lem:caratheodory}(b) as a $(d+1)$-point convex combination $\sum_{i=1}^{d+1} w'_i u'_i$ with $(w', u') \in \Delta_{d+1} \times S^{d+1}$. Yet $t\norm{z}^2 \le t(\norm{z}^2 + 1) \le -\ip{v}{z}$ yields
\[
\norm{v + tz}^2 = \delta + 2t\ip{v}{z} + t^2\norm{z}^2 \le \delta + t\ip{v}{z} < \delta = \Phi(w^*, u^*),
\]
contradicting minimality of $(w^*, u^*)$. Thus $\ip{v}{u} \ge \delta$ for all $u \in S$.

We now move the center slightly in the direction of the minimizing combination. We have $r^2 > 0$, since for $r^2 = 0$ any $u_0 \in S$ would satisfy $u_0 = 0$, contradicting $0 < \delta \le \ip{v}{u_0} = 0$. The closed subset $K_{\mathrm{far}} := \{x \in K' : \ip{v}{x - c^*} \le \delta/2\}$ of $K'$ contains no point of contact with the ball. Indeed, for $x \in K_{\mathrm{far}}$ we have $\norm{x - c^*}^2 < r^2$, since equality would give $x - c^* \in S$ and hence $\ip{v}{x - c^*} \ge \delta > \delta/2$. Compactness of $K_{\mathrm{far}}$ gives a uniform bound $M < r^2$ with $\norm{x - c^*}^2 \le M$ for all $x \in K_{\mathrm{far}}$. Take $M = 0$ if $K_{\mathrm{far}} = \emptyset$.

Set $B := 2(\delta + r^2) + \delta > 0$, $\varepsilon := \min\bigl(\frac{1}{2}, \frac{r^2 - M}{2B}\bigr) > 0$, and $c_{\mathrm{new}} := c^* + \varepsilon v$. For every $x \in K'$,
\[
\norm{x - c_{\mathrm{new}}}^2 = \norm{x - c^*}^2 - 2\varepsilon \ip{v}{x - c^*} + \varepsilon^2 \delta.
\]
\begin{itemize}
\item If $x \in K_{\mathrm{far}}$, Cauchy--Schwarz gives $|\ip{v}{x - c^*}|^2 \le \delta r^2 \le (\delta + r^2)^2$, so $-\ip{v}{x - c^*} \le \delta + r^2$. Using $\varepsilon^2 \le \varepsilon$ and $\varepsilon B \le (r^2 - M)/2$, we obtain
\[
\norm{x - c_{\mathrm{new}}}^2 \le M + 2\varepsilon(\delta + r^2) + \varepsilon \delta = M + \varepsilon B \le \frac{M + r^2}{2} < r^2.
\]
\item If $x \in K' \setminus K_{\mathrm{far}}$, then $\ip{v}{x - c^*} > \delta/2$, and $\varepsilon \le 1/2$ gives
\[
\norm{x - c_{\mathrm{new}}}^2 < r^2 - \varepsilon \delta + \frac{1}{2}\varepsilon \delta = r^2 - \frac{1}{2}\varepsilon \delta < r^2.
\]
\end{itemize}
Thus $\norm{x - c_{\mathrm{new}}}^2 < r^2$ for every $x \in K'$, contradicting Proposition~\ref{prop:meb}(ii). Therefore $\delta = 0$, i.e., $v = 0$.
\end{proof}

\begin{definition}[Contact system]\label{def:contact_system}
A \emph{contact system} of size $m$ at radius $r \ge 0$ in $\R^d$ consists of points $u_1, \dots, u_m \in \R^d$ and weights $w_1, \dots, w_m \in \R$ satisfying
\begin{equation}\label{eq:contact_axioms}
w_i \ge 0,\quad \sum_{i=1}^m w_i = 1,\quad \sum_{i=1}^m w_i u_i = 0,\quad \norm{u_i}^2 = r^2,\quad \norm{u_i - u_j}^2 \le 1 \quad (\forall i, j).
\end{equation}
\end{definition}

\begin{proposition}[Aligned contact system via Householder reflection]\label{prop:aligned}
Let $d \ge 1$ and let $K \subseteq \R^d$ be nonempty with $\norm{x - y}^2 \le 1$ for all $x, y \in K$. Then there exist $r \ge 0$, a contact system $(u_1, \dots, u_{d+1}; w_1, \dots, w_{d+1})$ at radius $r$ in $\R^d$, an index $i_0 \in \{1, \dots, d+1\}$, and an affine isometry $\Phi : \R^d \to \R^d$ with the following properties.
\begin{enumerate}
\item[(i)] $w_{i_0} \ge \frac{1}{d+1}$ and $u_{i_0} = r e_d$.
\item[(ii)] $\norm{\Phi(x) - \Phi(y)}^2 = \norm{x - y}^2$ for all $x, y \in \R^d$.
\item[(iii)] $\norm{\Phi(x)}^2 \le r^2$ and $\norm{\Phi(x) - u_j}^2 \le 1$ for all $x \in K$ and all $j \in \{1, \dots, d+1\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Apply Propositions~\ref{prop:meb} and~\ref{prop:contact_hull} to obtain $c^*$, $r \ge 0$, $u_1^*, \dots, u_{d+1}^* \in S$, and $w_1^*, \dots, w_{d+1}^*$. Choose $i_0 \in \{1, \dots, d+1\}$ maximizing $w_i^*$. Since $\sum_{i=1}^{d+1} w_i^* = 1$, we have $w_{i_0}^* \ge \frac{1}{d+1}$. For any vector $a \in \R^d$, define the Householder reflection
\[
H_a(x) := \begin{cases}
x & \text{if } \norm{a}^2 = 0, \\
x - \dfrac{2\ip{a}{x}}{\norm{a}^2} a & \text{if } \norm{a}^2 \neq 0.
\end{cases}
\]
Direct expansion shows that $H_a$ is linear and preserves inner products, $\ip{H_a(x)}{H_a(y)} = \ip{x}{y}$. Suppose $\norm{u_0}^2 = \norm{e}^2$ and set $a = u_0 - e$. If $a = 0$ then $u_0 = e$. Otherwise $2\ip{a}{u_0} = 2\norm{u_0}^2 - 2\ip{e}{u_0} = \norm{u_0}^2 + \norm{e}^2 - 2\ip{u_0}{e} = \norm{a}^2$, so $H_a(u_0) = u_0 - a = e$.

Set $a := u_{i_0}^* - r e_d$. Since $\norm{u_{i_0}^*}^2 = r^2 = \norm{r e_d}^2$, the reflection maps the chosen contact to the required point. Define $\Phi(x) := H_a(x - c^*)$ and put $u_j := H_a(u_j^*)$ and $w_j := w_j^*$. Linearity and orthogonality of $H_a$ preserve the contact-system axioms~\eqref{eq:contact_axioms} and give $u_{i_0} = r e_d$. Properties~(ii)--(iii) follow since $K \subseteq K'$ and $u_j^* + c^* \in K'$.
\end{proof}

\section{Contact-Point Covariance and Upper-Cap Exclusion}\label{sec:covariance}

Arman, Bondarenko, Prymak, and Radchenko~\cite[Lemma~6]{ArmanEtAl2026} proved a weighted second-moment inequality in dimension four by a sum of squares. Chalmers~\cite[Proposition~2]{Chalmers2026} used the trace of the residual covariance matrix to exclude diametral pairs at large circumradius. We give the argument for finite contact systems in dimension $d$, allowing zero weights. For two points in the upper cap we will bound a weighted sum of products in two ways. The distance constraints at the contacts give a lower bound, while the residual trace gives an upper bound when the two points are nearly diametral.

Fix a contact system $(u_1, \dots, u_m; w_1, \dots, w_m)$ at radius $r \ge 0$ in $\R^d$ (Definition~\ref{def:contact_system}). Set
\[
c := \frac{1}{2} - r^2,
\]
and define the weighted covariance and residual symmetric bilinear forms on $\R^d$ by
\[
C(x, y) := \sum_{i=1}^m w_i \ip{u_i}{x} \ip{u_i}{y}, \qquad D(x, y) := c\ip{x}{y} - C(x, y).
\]
We will use two consequences of~\eqref{eq:contact_axioms}.
\begin{enumerate}
\item[(a)] $\ip{u_i}{u_j} + c \ge 0$ for all $i, j$, since $1 \ge \norm{u_i - u_j}^2 = 2r^2 - 2\ip{u_i}{u_j}$.
\item[(b)] $\sum_{i=1}^m w_i \ip{u_i}{x} = \ip{\sum_{i=1}^m w_i u_i}{x} = 0$ for every $x \in \R^d$.
\end{enumerate}

We first prove the matrix inequality $C \preceq c I_d$ for $C = \sum_i w_i u_i u_i^T$, or equivalently $D \succeq 0$. One proof applies Perron--Frobenius theory to the nonnegative matrix with entries $\sqrt{w_i w_j}(\ip{u_i}{u_j} + c)$ on the support $\{i : w_i > 0\}$. We use the sum-of-squares argument of~\cite[Lemma~6]{ArmanEtAl2026}, which allows zero weights directly and avoids computing eigenvalues.

\begin{theorem}[Contact covariance inequality, generalizing Arman et al.~\cite{ArmanEtAl2026}]\label{thm:cov_psd}
For every contact system in $\R^d$ and every $x \in \R^d$,
\[
D(x, x) \ge 0, \qquad \text{that is,} \qquad \sum_{i=1}^m w_i \ip{u_i}{x}^2 \le \Bigl(\frac{1}{2} - r^2\Bigr)\norm{x}^2.
\]
\end{theorem}

\begin{proof}
Set $a_i := \ip{u_i}{x}$, $S := \sum_{i=1}^m w_i a_i^2 = C(x, x) \ge 0$, and $v := \sum_{i=1}^m w_i a_i u_i \in \R^d$. For each $i$, property~(b) and $\sum_j w_j = 1$ give
\[
\sum_{j=1}^m w_j (\ip{u_i}{u_j} + c) = \sum_{j=1}^m w_j \ip{u_i}{u_j} + c \sum_{j=1}^m w_j = c.
\]
Expanding $\norm{v}^2$ and using $\sum_i w_i a_i = 0$, we also have
\[
\sum_{i=1}^m \sum_{j=1}^m w_i w_j (\ip{u_i}{u_j} + c) a_i a_j
= \sum_{i,j} w_i w_j \ip{u_i}{u_j} a_i a_j + c\Bigl(\sum_{i=1}^m w_i a_i\Bigr)^2
= \norm{v}^2.
\]
Since $w_i \ge 0$ and $\ip{u_i}{u_j} + c \ge 0$, we can use these two identities in the following sum of squares.
\begin{align*}
0 &\le \sum_{i=1}^m \sum_{j=1}^m w_i w_j (\ip{u_i}{u_j} + c)(a_i - a_j)^2 \\
  &= \sum_i w_i a_i^2 \sum_j w_j(\ip{u_i}{u_j}+c) + \sum_j w_j a_j^2 \sum_i w_i(\ip{u_j}{u_i}+c) - 2\sum_{i,j} w_i w_j(\ip{u_i}{u_j}+c)a_i a_j \\
  &= 2(cS - \norm{v}^2),
\end{align*}
so $\norm{v}^2 \le cS$. On the other hand, $\ip{x}{v} = \sum_{i=1}^m w_i a_i \ip{x}{u_i} = S$. By the Cauchy--Schwarz inequality,
\[
S^2 = \ip{x}{v}^2 \le \norm{x}^2 \norm{v}^2 \le c\norm{x}^2 S.
\]
If $S > 0$, dividing by $S$ gives $S \le c\norm{x}^2$. If $S = 0$, observe that
\[
c = \sum_{i=1}^m w_i c = \sum_{i=1}^m \sum_{j=1}^m w_i w_j (\ip{u_i}{u_j} + c) \ge 0,
\]
so again $S = 0 \le c\norm{x}^2$. Hence $D(x, x) = c\norm{x}^2 - S \ge 0$.
\end{proof}

\begin{theorem}[Elementary trace bound]\label{thm:trace}
For every contact system in $\R^d$ and every $z \in \R^d$,
\[
D(z, z) \le \Bigl(\frac{d}{2} - (d+1)r^2\Bigr)\norm{z}^2.
\]
\end{theorem}

\begin{proof}
If $z = 0$, both sides are $0$. Assume $\norm{z}^2 > 0$. To estimate the residual in the direction of the given vector, apply the covariance inequality in the orthogonal directions. For each $\ell \in \{1, \dots, d\}$ set $v_\ell := \norm{z}^2 e_\ell - z_\ell z \in \R^d$. Expanding gives
\[
\sum_{\ell=1}^d \norm{v_\ell}^2 = \sum_{\ell=1}^d \bigl(\norm{z}^4 - 2\norm{z}^2 z_\ell^2 + z_\ell^2 \norm{z}^2\bigr) = (d - 1)\norm{z}^4,
\]
and for every $u \in \R^d$, since $\ip{u}{v_\ell} = \norm{z}^2 u_\ell - z_\ell \ip{u}{z}$,
\[
\sum_{\ell=1}^d \ip{u}{v_\ell}^2 = \sum_{\ell=1}^d \bigl(\norm{z}^4 u_\ell^2 - 2\norm{z}^2 \ip{u}{z} u_\ell z_\ell + \ip{u}{z}^2 z_\ell^2\bigr) = \norm{z}^2\bigl(\norm{z}^2 \norm{u}^2 - \ip{u}{z}^2\bigr).
\]
By Theorem~\ref{thm:cov_psd} each $v_\ell$ gives a nonnegative residual. Summing over $\ell$ and using $\norm{u_i}^2 = r^2$ and $\sum_i w_i = 1$, we obtain
\begin{align*}
0 &\le \sum_{\ell=1}^d D(v_\ell, v_\ell)
= c(d-1)\norm{z}^4 - \sum_{i=1}^m w_i \norm{z}^2\bigl(\norm{z}^2 r^2 - \ip{u_i}{z}^2\bigr) \\
&= c(d-1)\norm{z}^4 - \norm{z}^2\bigl(r^2\norm{z}^2 - C(z, z)\bigr)
= \norm{z}^2\Bigl[(dc - r^2)\norm{z}^2 - D(z, z)\Bigr].
\end{align*}
Dividing by $\norm{z}^2 > 0$ and substituting $dc - r^2 = d(\frac{1}{2} - r^2) - r^2 = \frac{d}{2} - (d+1)r^2$ gives the claimed bound.
\end{proof}

\begin{corollary}[Jung's theorem~\cite{Jung1901}]\label{cor:jung}
For every $d \ge 1$ and every contact system at radius $r \ge 0$ in $\R^d$,
\[
r^2 \le \frac{d}{2(d+1)}.
\]
Combined with Proposition~\ref{prop:aligned}, this recovers the geometric form of Jung's theorem for every bounded set of diameter at most $1$ in $\R^d$.
\end{corollary}

\begin{proof}
Applying Theorems~\ref{thm:cov_psd} and~\ref{thm:trace} at $z = e_1$ ($\norm{e_1}^2 = 1$) gives $0 \le D(e_1, e_1) \le \frac{d}{2} - (d+1)r^2$.
\end{proof}

\begin{lemma}[Polarization and quantitative weighted-product identity]\label{lem:wprod}
Let $(u, w)$ be a contact system at radius $r \ge 0$ in $\R^d$. The following statements hold for any $x, y \in \R^d$.
\begin{enumerate}
\item[(a)] $-D(x, y) \le \frac{1}{4} D(x - y, x - y)$.
\item[(b)] Setting $\delta_x := r^2 - \norm{x}^2$, $\delta_y := r^2 - \norm{y}^2$, $h_x := c + \frac{\delta_x}{2}$, and $h_y := c + \frac{\delta_y}{2}$, we have
\begin{equation}\label{eq:wprod}
Q := \sum_{i=1}^m w_i (\ip{u_i}{x} + h_x)(\ip{u_i}{y} + h_y)
= \frac{c(1 - \norm{x - y}^2)}{2} + \frac{\delta_x \delta_y}{4} - D(x, y).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By bilinearity and symmetry, $D(x-y, x-y) - D(x+y, x+y) = -4D(x, y)$. Since $D(x+y, x+y) \ge 0$ by Theorem~\ref{thm:cov_psd}, $-D(x, y) \le \frac{1}{4}D(x-y, x-y)$.

(b) Expanding $Q$ and using $\sum_i w_i \ip{u_i}{x} = \sum_i w_i \ip{u_i}{y} = 0$ and $\sum_i w_i = 1$ yields $Q = C(x, y) + h_x h_y = c\ip{x}{y} - D(x, y) + h_x h_y$. Substituting
\[
2\ip{x}{y} = \norm{x}^2 + \norm{y}^2 - \norm{x - y}^2 = 2r^2 - \delta_x - \delta_y - \norm{x - y}^2 = 1 - 2c - \delta_x - \delta_y - \norm{x - y}^2
\]
and $h_x h_y = c^2 + \frac{c}{2}(\delta_x + \delta_y) + \frac{\delta_x \delta_y}{4}$ cancels the terms in $c^2$ and $\frac{c}{2}(\delta_x + \delta_y)$, giving~\eqref{eq:wprod}.
\end{proof}

\begin{theorem}[Quantitative upper-cap diameter exclusion]\label{thm:cov_cap}
Let $d \ge 1$ and let $(u, w)$ be a contact system of size $m$ at radius $r$ in $\R^d$ with $0 < r_{\mathrm{lo}} \le r$ and $r^2 \le \frac{d}{2(d+1)}$. Suppose a distinguished contact $i_0$ obeys $w_{i_0} \ge \frac{1}{d+1}$ and $u_{i_0} = r e_d$. Let $x_m \ge 0$ and $\varepsilon \ge 0$, and define
\[
c_{\mathrm{lo}} := \frac{1}{2(d+1)}, \qquad
\tau_{\mathrm{hi}} := \frac{d}{2} - (d+1)r_{\mathrm{lo}}^2, \qquad
S_{\mathrm{hi}} := \frac{d}{d+1} - \frac{1-\varepsilon}{2} - 2x_m^2.
\]
Assume that the strict algebraic gap inequality
\begin{equation}\label{eq:cov_gap}
\frac{1}{d+1}\bigl(r_{\mathrm{lo}} x_m + c_{\mathrm{lo}}\bigr)^2 > \frac{(\tfrac{1}{2} - r_{\mathrm{lo}}^2)\varepsilon}{2} + \frac{\max(0, S_{\mathrm{hi}})^2}{16} + \frac{\tau_{\mathrm{hi}}}{4}
\end{equation}
holds. Then any two points $x, y \in \overline{B}(0, r)$ satisfying $\norm{x - y}^2 \le 1$, $\norm{x - u_i}^2 \le 1$, $\norm{y - u_i}^2 \le 1$ for all $i \in \{1, \dots, m\}$, and $x_d, y_d \ge x_m$ obey $\norm{x - y}^2 \le 1 - \varepsilon$.
\end{theorem}

\begin{proof}
Suppose that $\norm{x - y}^2 > 1 - \varepsilon$. Define $\delta_x, \delta_y, h_x, h_y, Q$ as in Lemma~\ref{lem:wprod}. Since $x,y \in \overline{B}(0,r)$, we have $\delta_x, \delta_y \ge 0$. The radius bounds give $c_{\mathrm{lo}} = \frac{1}{2} - \frac{d}{2(d+1)} \le c \le \frac{1}{2} - r_{\mathrm{lo}}^2$. For each $i$, the constraint $\norm{x - u_i}^2 \le 1$ determines the sign of one factor in the product. Indeed, using $\norm{u_i}^2 = r^2$ and $\norm{x}^2 = r^2 - \delta_x$ gives
\[
\ip{u_i}{x} + h_x = \ip{u_i}{x} + \frac{1}{2} - r^2 + \frac{\delta_x}{2} = \frac{1 - \norm{x - u_i}^2}{2} \ge 0,
\]
and similarly $\ip{u_i}{y} + h_y \ge 0$. Every summand in $Q$ is therefore nonnegative. The single term $i = i_0$ suffices for a lower bound. Since $\ip{u_{i_0}}{x} = r x_d \ge r_{\mathrm{lo}} x_m$ and $h_x \ge c_{\mathrm{lo}}$, with the same bounds for $y$, we have
\begin{equation}\label{eq:q_lo}
Q \ge w_{i_0}(\ip{u_{i_0}}{x} + h_x)(\ip{u_{i_0}}{y} + h_y) \ge \frac{1}{d+1}\bigl(r_{\mathrm{lo}} x_m + c_{\mathrm{lo}}\bigr)^2.
\end{equation}

We estimate the three terms on the right of~\eqref{eq:wprod} separately.
\begin{enumerate}
\item Since $0 \le 1 - \norm{x - y}^2 < \varepsilon$ and $0 \le c \le \frac{1}{2} - r_{\mathrm{lo}}^2$, we have $\frac{c(1 - \norm{x - y}^2)}{2} \le \frac{(\frac{1}{2} - r_{\mathrm{lo}}^2)\varepsilon}{2}$.
\item By Lemma~\ref{lem:wprod}(a), Theorem~\ref{thm:trace}, $\norm{x - y}^2 \le 1$, and $r \ge r_{\mathrm{lo}}$,
\[
-D(x, y) \le \frac{1}{4}D(x - y, x - y) \le \frac{1}{4}\Bigl(\frac{d}{2} - (d+1)r^2\Bigr)\norm{x - y}^2 \le \frac{\tau_{\mathrm{hi}}}{4}.
\]
\item By the parallelogram identity $\norm{x + y}^2 + \norm{x - y}^2 = 2(\norm{x}^2 + \norm{y}^2)$, together with $\norm{x + y}^2 \ge (x_d + y_d)^2 \ge 4x_m^2$, $\norm{x - y}^2 > 1 - \varepsilon$, and $2r^2 \le \frac{d}{d+1}$,
\[
\delta_x + \delta_y = 2r^2 - \frac{\norm{x + y}^2 + \norm{x - y}^2}{2} \le \frac{d}{d+1} - 2x_m^2 - \frac{1 - \varepsilon}{2} = S_{\mathrm{hi}} \le \max(0, S_{\mathrm{hi}}).
\]
Since $\delta_x, \delta_y \ge 0$, the inequality $4\delta_x \delta_y \le (\delta_x + \delta_y)^2$ yields $\frac{\delta_x \delta_y}{4} \le \frac{\max(0, S_{\mathrm{hi}})^2}{16}$.
\end{enumerate}
Substituting these three estimates into~\eqref{eq:wprod} and comparing with~\eqref{eq:q_lo} contradicts~\eqref{eq:cov_gap}. Thus $\norm{x - y}^2 \le 1 - \varepsilon$.
\end{proof}

\begin{remark}\label{rem:cap_scope}
Theorem~\ref{thm:cov_cap} bounds the diameter of the portion of $K$ in the cap. Both $x, y$ must satisfy the distance constraints at every contact of $K$. At the Case~II cut height in $d=8$, the full cap of the Lassak lens has horizontal diameter greater than $1$. A strict gap at $\varepsilon = 0$ persists by continuity for sufficiently small positive $\varepsilon$. For both dimensions we check the gap directly at $\varepsilon = 1/10000$.
\end{remark}

\section{Rational Cone Partitions and Derivative-Free Lens Geometry}\label{sec:cones}

\subsection{Weighted Normal-Cone Covers \texorpdfstring{$W_k(\alpha)$}{Wk(alpha)}}

For an integer $k \ge 2$ and a weight $\alpha > 0$, let $\mathcal{G}_k(\alpha) \subset \R^k$ be the generator set used by Tolmachev~\cite{Tolmachev2026} and Tanaka~\cite{Tanaka2026}. It consists of two families.
\begin{itemize}
\item The $2k$ \emph{cross-polytope generators} $\pm \alpha e_j$ for $j \in \{1, \dots, k\}$.
\item The $2^{k-1}$ \emph{halved-$k$-cube generators} $s \in \{-1, +1\}^k$ having an even number of $-1$ coordinates.
\end{itemize}
Thus $|\mathcal{G}_k(\alpha)| = 2k + 2^{k-1}$. There are $78$ generators for $k = 7$ and $26$ for $k = 5$. To each $g \in \mathcal{G}_k(\alpha)$ we associate its closed normal cone
\[
\mathcal{K}_g := \bigl\{u \in \R^k : \ip{g'}{u} \le \ip{g}{u} \text{ for all } g' \in \mathcal{G}_k(\alpha)\bigr\}.
\]
For each $u \in \R^k$, a maximizer of $g \mapsto \ip{g}{u}$ exists on the finite nonempty set $\mathcal{G}_k(\alpha)$. Thus $\{\mathcal{K}_g\}_{g \in \mathcal{G}_k(\alpha)}$ covers $\R^k$.

In dimension seven we retain the weight $\alpha = \frac{59}{25}$ and angular tolerance $\mu = \frac{61}{1000}$ that Tanaka~\cite{Tanaka2026} used in Tolmachev's construction~\cite[Proposition~5.2]{Tolmachev2026}. Tanaka's certificate uses the identity and all-ones matrices. Here a single rank-one term determined by $c_{0,7}$ suffices. In dimension five the same argument gives an $81$-entry integer bilinear certificate for the weight $\alpha = \frac{67}{32}$ and tolerance $\mu = \frac{9}{100}$.

\subsection{Cross-Cone Bounds}

\begin{lemma}[Cap angle to inner product]\label{lem:cap_angle}
Let $\kappa \ge 1$ and $j \in \{1, \dots, k\}$. If $u, v \in \R^k$ satisfy $\norm{u}^2 \le \kappa u_j^2$, $\norm{v}^2 \le \kappa v_j^2$, and $u_j v_j \ge 0$, then
\[
\ip{u}{v} \ge \Bigl(\frac{2}{\kappa} - 1\Bigr)\norm{u}\norm{v}.
\]
\end{lemma}

\begin{proof}
Write $u = u_j e_j + u_\perp$ and $v = v_j e_j + v_\perp$ with $u_{\perp, j} = v_{\perp, j} = 0$. From $u_j v_j \ge 0$ and $\norm{u}^2 \norm{v}^2 \le \kappa^2 (u_j v_j)^2$, we obtain $u_j v_j \ge \frac{1}{\kappa}\norm{u}\norm{v}$. Moreover, $\norm{u_\perp}^2 = \norm{u}^2 - u_j^2 \le (1 - \frac{1}{\kappa})\norm{u}^2$ and similarly for $v_\perp$, so Cauchy--Schwarz gives $-\ip{u_\perp}{v_\perp} \le (1 - \frac{1}{\kappa})\norm{u}\norm{v}$. Adding the two bounds yields $\ip{u}{v} = u_j v_j + \ip{u_\perp}{v_\perp} \ge (\frac{2}{\kappa} - 1)\norm{u}\norm{v}$.
\end{proof}

\begin{lemma}[Two-peak sum-of-squares bound]\label{lem:two_peak}
Let $I$ be a finite index set, $M \ge 0$, and $M \le S \le 2M$. If $0 \le a_i \le M$ for all $i \in I$ and $T := \sum_{i \in I} a_i \le S$, then
\[
\sum_{i \in I} a_i^2 \le M^2 + (S - M)^2.
\]
\end{lemma}

\begin{proof}
If $I = \emptyset$, the claim is trivial. Otherwise let $m := \max_{i \in I} a_i = a_{i_0} \in [0, M]$. Then
\[
\sum_{i \neq i_0} a_i^2 \le m \sum_{i \neq i_0} a_i = m(T - m) \qquad \text{and} \qquad \sum_{i \neq i_0} a_i^2 \le \Bigl(\sum_{i \neq i_0} a_i\Bigr)^2 = (T - m)^2.
\]
If $T \le M$, then $\sum_{i \in I} a_i^2 \le m^2 + m(T - m) = mT \le T^2 \le M^2 \le M^2 + (S - M)^2$. Suppose $M < T \le S \le 2M$. Since $M^2 + (T - M)^2 \le M^2 + (S - M)^2$, it suffices to prove the sharper bound on the left. The choice between the two estimates above depends on the size of $m$.
\begin{itemize}
\item If $m \ge T/2$, then $\sum_{i \in I} a_i^2 \le m^2 + (T - m)^2 \le M^2 + (T - M)^2$, because $\bigl(M^2 + (T - M)^2\bigr) - \bigl(m^2 + (T - m)^2\bigr) = 2(M - m)\bigl(m - (T - M)\bigr) \ge 0$.
\item If $m < T/2$, then $\sum_{i \in I} a_i^2 \le mT \le \frac{T^2}{2} \le M^2 + (T - M)^2$, because $M^2 + (T - M)^2 - \frac{T^2}{2} = \frac{1}{2}(T - 2M)^2 \ge 0$. \qedhere
\end{itemize}
\end{proof}

\begin{proposition}[Cross-cone bounds for $W_7(59/25)$ and $W_5(67/32)$]\label{prop:cross}
\leavevmode
\begin{enumerate}
\item[(a)] Every $u \in \mathcal{K}_{\pm \frac{59}{25} e_j}$ in $W_7(59/25)$ satisfies $\norm{u}^2 \le \frac{1331}{625} u_j^2$. Consequently, any $u, v$ in the same cross cone of $W_7(59/25)$ satisfy $\ip{u}{v} \ge -\frac{81}{1331}\norm{u}\norm{v} \ge -\frac{61}{1000}\norm{u}\norm{v}$.
\item[(b)] Every $u \in \mathcal{K}_{\pm \frac{67}{32} e_j}$ in $W_5(67/32)$ satisfies $\norm{u}^2 \le \frac{2249}{1024} u_j^2$. Consequently, any $u, v$ in the same cross cone of $W_5(67/32)$ satisfy $\ip{u}{v} \ge -\frac{201}{2249}\norm{u}\norm{v} \ge -\frac{9}{100}\norm{u}\norm{v}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For general $k \ge 2$, $\alpha > 0$, and $u \in \mathcal{K}_{\pm \alpha e_j}$, let $u_0 := \pm u_j$. Comparison with $\pm \alpha e_i$ gives $\alpha |u_i| \le \alpha u_0$, hence $0 \le |u_i| \le u_0$ for all $i$. Arrange $|u_1|, \dots, |u_k|$ in decreasing order $a_1 \ge a_2 \ge \dots \ge a_k \ge 0$, so $a_1 = u_0$ and $\norm{u}^2 = u_0^2 + \sum_{i=2}^k a_i^2$. Let $s_{\mathrm{nat}} \in \{-1, +1\}^k$ match the signs of $u$, taking $+1$ on zero entries. If $s_{\mathrm{nat}}$ has an even number of $-1$s, the inequality $\ip{s_{\mathrm{nat}}}{u} \le \alpha u_0$ gives $\sum_{i=2}^k a_i \le (\alpha - 1)u_0$ (the \emph{even case}). If $s_{\mathrm{nat}}$ has an odd number of $-1$s, change the sign at a coordinate attaining $a_k$. This gives an even-parity generator $s_{\mathrm{flip}} \in \mathcal{G}_k(\alpha)$, so $\ip{s_{\mathrm{flip}}}{u} \le \alpha u_0$ gives $\sum_{i=2}^{k-1} a_i - a_k \le (\alpha - 1)u_0$ (the \emph{odd case}).

\smallskip
\noindent\emph{Proof of (a) ($k = 7$, $\alpha = 59/25$).}
In the even case, $\sum_{i=2}^7 a_i \le \frac{34}{25}u_0$, so Lemma~\ref{lem:two_peak} with $M = u_0$ and $S = \frac{34}{25}u_0$ yields $\sum_{i=2}^7 a_i^2 \le u_0^2 + (\frac{9}{25}u_0)^2 = \frac{706}{625}u_0^2$, whence $\norm{u}^2 \le \frac{1331}{625}u_0^2$.

In the odd case, set $t := a_7 \in [0, u_0]$ and $B := \sum_{i=2}^6 (a_i - t) \ge 0$. From $5t \le \sum_{i=2}^6 a_i \le \frac{34}{25}u_0 + t$, we have $t \le \frac{17}{50}u_0$ and $B \le \frac{34}{25}u_0 - 4t$. Expanding around $t$ gives
\[
\sum_{i=2}^7 a_i^2 = \sum_{i=2}^6 (a_i - t)^2 + 2tB + 6t^2.
\]
\begin{itemize}
\item If $t \ge \frac{3}{25}u_0$, then $\sum_{i=2}^6 (a_i - t)^2 \le B^2$, and since $B \le \frac{34}{25}u_0 - 4t$,
\begin{align*}
\frac{706}{625}u_0^2 - \sum_{i=2}^7 a_i^2
&\ge \frac{706}{625}u_0^2 - \Bigl(\frac{34}{25}u_0 - 4t\Bigr)^2 - 2t\Bigl(\frac{34}{25}u_0 - 4t\Bigr) - 6t^2 \\
&= 14\Bigl(t - \frac{3}{25}u_0\Bigr)\Bigl(\frac{17}{50}u_0 - t\Bigr) + \frac{43}{25}u_0\Bigl(t - \frac{3}{25}u_0\Bigr) + \frac{36}{625}u_0^2 \ge 0.
\end{align*}
\item If $0 \le t < \frac{3}{25}u_0$, then $u_0 - t < \frac{34}{25}u_0 - 4t \le 2(u_0 - t)$. Applying Lemma~\ref{lem:two_peak} to $\{a_i - t\}_{i=2}^6$ with $M = u_0 - t$ and $S = \frac{34}{25}u_0 - 4t$ gives
\begin{align*}
\sum_{i=2}^7 a_i^2
&\le (u_0 - t)^2 + \Bigl(\frac{9}{25}u_0 - 3t\Bigr)^2 + 2t\Bigl(\frac{34}{25}u_0 - 4t\Bigr) + 6t^2 \\
&= \frac{706}{625}u_0^2 - t\Bigl(\frac{36}{25}u_0 - 8t\Bigr) \le \frac{706}{625}u_0^2,
\end{align*}
since $8t < \frac{24}{25}u_0 < \frac{36}{25}u_0$.
\end{itemize}
In all cases $\norm{u}^2 \le \frac{1331}{625}u_j^2$ (attained in $\mathcal{K}_{\frac{59}{25}e_1}$ at $(1, 1, \frac{9}{25}, 0, 0, 0, 0)$). Lemma~\ref{lem:cap_angle} gives $2/\kappa - 1 = 2 \cdot \frac{625}{1331} - 1 = -\frac{81}{1331} > -\frac{61}{1000}$.

\smallskip
\noindent\emph{Proof of (b) ($k = 5$, $\alpha = 67/32$).}
In the even case, $\sum_{i=2}^5 a_i \le \frac{35}{32}u_0$, so Lemma~\ref{lem:two_peak} gives $\sum_{i=2}^5 a_i^2 \le u_0^2 + (\frac{3}{32}u_0)^2 = \frac{1033}{1024}u_0^2 \le \frac{1225}{1024}u_0^2$ (attaining $\norm{u}^2 = \frac{2057}{1024}u_0^2$ in $\mathcal{K}_{\frac{67}{32}e_1}$ at $(1, 1, \frac{3}{32}, 0, 0)$).

In the odd case, set $t := a_5 \in [0, u_0]$ and $B := \sum_{i=2}^4 (a_i - t) \ge 0$. From $3t \le \sum_{i=2}^4 a_i \le \frac{35}{32}u_0 + t$, we have $t \le \frac{35}{64}u_0$ and $B \le \frac{35}{32}u_0 - 2t$. Expanding gives $\sum_{i=2}^5 a_i^2 = \sum_{i=2}^4 (a_i - t)^2 + 2tB + 4t^2$.
\begin{itemize}
\item If $t \ge \frac{3}{32}u_0$, then $\sum_{i=2}^4 (a_i - t)^2 \le B^2$ and
\[
\frac{1225}{1024}u_0^2 - \sum_{i=2}^5 a_i^2
\ge \frac{1225}{1024}u_0^2 - \Bigl(\frac{35}{32}u_0 - 2t\Bigr)^2 - 2t\Bigl(\frac{35}{32}u_0 - 2t\Bigr) - 4t^2
= 4t\Bigl(\frac{35}{64}u_0 - t\Bigr) \ge 0.
\]
\item If $0 \le t < \frac{3}{32}u_0$, then $u_0 - t < \frac{35}{32}u_0 - 2t \le 2(u_0 - t)$, and Lemma~\ref{lem:two_peak} yields
\[
\sum_{i=2}^5 a_i^2 \le (u_0 - t)^2 + \Bigl(\frac{3}{32}u_0 - t\Bigr)^2 + 2t\Bigl(\frac{35}{32}u_0 - 2t\Bigr) + 4t^2 = \frac{1033}{1024}u_0^2 + 2t^2 < \frac{1051}{1024}u_0^2 < \frac{1225}{1024}u_0^2.
\]
\end{itemize}
Thus $\norm{u}^2 \le \frac{2249}{1024}u_j^2$ (attained in $\mathcal{K}_{\frac{67}{32}e_1}$ at the odd-parity vector $(1, \frac{35}{64}, \frac{35}{64}, \frac{35}{64}, -\frac{35}{64})$). Lemma~\ref{lem:cap_angle} gives $2/\kappa - 1 = -\frac{201}{2249} > -\frac{9}{100}$.
\end{proof}

\subsection{Halved-Cube Cone Bounds via Integer Bilinear Certificates}

Let $u, v \in \mathcal{K}_s$ for a halved-$k$-cube generator $s \in \{-1, +1\}^k$ with an even number of $-1$s. The sign change $\tilde{u}_i := s_i u_i$, $\tilde{v}_i := s_i v_i$ preserves norms and inner products. For distinct $i, j$, changing the signs of the generator in coordinates $i$ and $j$ preserves parity. The resulting generator $s' \in \mathcal{G}_k(\alpha)$ satisfies $\ip{s}{u} - \ip{s'}{u} = 2(\tilde{u}_i + \tilde{u}_j) \ge 0$. Comparison with $\pm \alpha e_j$ gives $\sum_{\ell=1}^k \tilde{u}_\ell \ge \alpha |\tilde{u}_j|$. Choose permutations $\sigma, \tau \in S_k$ such that $x := \tilde{u} \circ \sigma$ and $y := \tilde{v} \circ \tau$ are in nonincreasing order ($x_1 \ge \dots \ge x_k$, $y_1 \ge \dots \ge y_k$). With $\rev(y)_i := y_{k+1-i}$, the rearrangement inequality~\cite[Theorem~368]{HLP1952} gives
\[
\ip{u}{v} = \ip{\tilde{u}}{\tilde{v}} = \ip{x}{y \circ (\tau^{-1}\sigma)} \ge \ip{x}{\rev(y)},
\]
while both $x$ and $y$ lie in the sorted chamber
\[
\mathcal{C}_k(\alpha) := \Bigl\{x \in \R^k : x_1 \ge x_2 \ge \dots \ge x_k,\quad x_{k-1} + x_k \ge 0,\quad \sum_{i=1}^k x_i \ge \alpha x_1\Bigr\}.
\]
For $k = 7$ and $\alpha = 59/25$, the $15$ extreme rays of $\mathcal{C}_7(59/25)$ in Table~\ref{tab:rays7} are integer rescalings of the rational rays tabulated by Tanaka~\cite[Table~4]{Tanaka2026}.

\begin{lemma}[Explicit nonnegative chamber decompositions]\label{lem:decomp}
\leavevmode
\begin{enumerate}
\item[(a)] Every $x \in \mathcal{C}_7(59/25)$ is a nonnegative linear combination $x = \sum_{a=0}^{14} p_a r_a^{(7)}$ ($p_a \ge 0$) of the $15$ integer rays $r_0^{(7)}, \dots, r_{14}^{(7)} \in \Z^7$ listed in Table~\ref{tab:rays7}.
\item[(b)] Every $x \in \mathcal{C}_5(67/32)$ is a nonnegative linear combination $x = \sum_{a=0}^{8} p_a r_a^{(5)}$ ($p_a \ge 0$) of the $9$ integer rays $r_0^{(5)}, \dots, r_{8}^{(5)} \in \Z^5$ listed in Table~\ref{tab:rays5}.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Define the nonnegative gap variables $a_1 := x_1 - x_2$, $a_2 := x_2 - x_3$, $\ell_0 := x_3 - x_4$, $\ell_1 := x_4 - x_5$, $\ell_2 := x_5 - x_6$, $\ell_3 := \frac{1}{2}(x_6 + x_7)$, and $\ell_4 := \frac{1}{2}(x_6 - x_7)$. The constraint $\sum_{i=1}^7 x_i \ge \frac{59}{25}x_1$ is identically
\[
\frac{34}{25}a_1 + \frac{9}{25}a_2 \le S := \frac{16}{25}\ell_0 + \frac{41}{25}\ell_1 + \frac{66}{25}\ell_2 + \frac{116}{25}\ell_3 + \frac{66}{25}\ell_4.
\]
If $S = 0$, then all seven nonnegative gap variables vanish and hence $x = 0$ (take $p_a = 0$). If $S > 0$, set $t_1 := \frac{34 a_1}{25 S} \ge 0$, $t_2 := \frac{9 a_2}{25 S} \ge 0$, and $t_0 := 1 - t_1 - t_2 \ge 0$, and define
\[
p = \Bigl(\ell_0 t_0, \frac{\ell_0 t_1}{17}, \frac{\ell_0 t_2}{9},\;
          \ell_1 t_0, \frac{\ell_1 t_1}{34}, \frac{\ell_1 t_2}{9},\;
          \ell_2 t_0, \frac{\ell_2 t_1}{17}, \frac{\ell_2 t_2}{3},\;
          \ell_3 t_0, \frac{\ell_3 t_1}{17}, \frac{\ell_3 t_2}{9},\;
          \ell_4 t_0, \frac{\ell_4 t_1}{17}, \frac{\ell_4 t_2}{3}\Bigr).
\]
Expanding $\sum_{a=0}^{14} p_a r_a^{(7)}$ and using $t_0 + t_1 + t_2 = 1$ recovers $x$. For example, the seventh coordinate is $(\ell_3 - \ell_4)(t_0 + t_1 + t_2) = x_7$ and the sixth is $(\ell_3 + \ell_4)(t_0 + t_1 + t_2) = x_6$. The first two successive differences are $\frac{25}{34} S t_1 = a_1$ and $\frac{25}{9} S t_2 = a_2$, respectively.

(b) Define the nonnegative gap variables $a_1 := x_1 - x_2$, $a_2 := x_2 - x_3$, $\ell_0 := x_3 - x_4$, $\ell_1 := \frac{1}{2}(x_4 + x_5)$, and $\ell_2 := \frac{1}{2}(x_4 - x_5)$. The constraint $\sum_{i=1}^5 x_i \ge \frac{67}{32}x_1$ is identically
\[
\frac{35}{32}a_1 + \frac{3}{32}a_2 \le S := \frac{29}{32}\ell_0 + \frac{93}{32}\ell_1 + \frac{29}{32}\ell_2.
\]
If $S = 0$, then $x = 0$. If $S > 0$, set $t_1 := \frac{35 a_1}{32 S} \ge 0$, $t_2 := \frac{3 a_2}{32 S} \ge 0$, $t_0 := 1 - t_1 - t_2 \ge 0$, and
\[
p = \Bigl(\ell_0 t_0, \frac{\ell_0 t_1}{35}, \frac{\ell_0 t_2}{3},\;
          \ell_1 t_0, \frac{\ell_1 t_1}{35}, \ell_1 t_2,\;
          \ell_2 t_0, \frac{\ell_2 t_1}{35}, \frac{\ell_2 t_2}{3}\Bigr).
\]
Expanding in each coordinate gives $x = \sum_{a=0}^{8} p_a r_a^{(5)}$.
\end{proof}

\begin{table}[ht]
\centering
\caption{The $15$ exact integer chamber rays $r_0^{(7)}, \dots, r_{14}^{(7)} \in \Z^7$ of $\mathcal{C}_7(59/25)$ (integer rescalings of Tanaka~\cite[Table~4]{Tanaka2026}) and their inner products with $c_{0,7} = (77, 26, 26, 26, 26, 26, -26)$.}
\label{tab:rays7}
\smallskip
\footnotesize
\begin{tabular}{@{}rrr@{\qquad}rrr@{}}
\toprule
$a$ & $r_a^{(7)}$ & $\ip{c_{0,7}}{r_a^{(7)}}$ & $a$ & $r_a^{(7)}$ & $\ip{c_{0,7}}{r_a^{(7)}}$ \\
\midrule
0 & $(1, 1, 1, 0, 0, 0, 0)$ & $129$ & 8 & $(25, 25, 3, 3, 3, 0, 0)$ & $2809$ \\
1 & $(25, 17, 17, 0, 0, 0, 0)$ & $2809$ & 9 & $(1, 1, 1, 1, 1, 1, 1)$ & $181$ \\
2 & $(25, 25, 9, 0, 0, 0, 0)$ & $2809$ & 10 & $(75, 17, 17, 17, 17, 17, 17)$ & $7543$ \\
3 & $(1, 1, 1, 1, 0, 0, 0)$ & $155$ & 11 & $(125, 125, 9, 9, 9, 9, 9)$ & $13577$ \\
4 & $(75, 34, 34, 34, 0, 0, 0)$ & $8427$ & 12 & $(1, 1, 1, 1, 1, 1, -1)$ & $233$ \\
5 & $(50, 50, 9, 9, 0, 0, 0)$ & $5618$ & 13 & $(50, 17, 17, 17, 17, 17, -17)$ & $6502$ \\
6 & $(1, 1, 1, 1, 1, 0, 0)$ & $181$ & 14 & $(25, 25, 3, 3, 3, 3, -3)$ & $2965$ \\
7 & $(50, 17, 17, 17, 17, 0, 0)$ & $5618$ & & & \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{The $9$ exact integer chamber rays $r_0^{(5)}, \dots, r_{8}^{(5)} \in \Z^5$ of $\mathcal{C}_5(67/32)$ and their inner products with $c_{0,5} = (67, 37, 37, 37, -37)$.}
\label{tab:rays5}
\smallskip
\footnotesize
\begin{tabular}{@{}rrr@{\qquad}rrr@{}}
\toprule
$a$ & $r_a^{(5)}$ & $\ip{c_{0,5}}{r_a^{(5)}}$ & $a$ & $r_a^{(5)}$ & $\ip{c_{0,5}}{r_a^{(5)}}$ \\
\midrule
0 & $(1, 1, 1, 0, 0)$ & $141$ & 5 & $(32, 32, 1, 1, 1)$ & $3365$ \\
1 & $(64, 35, 35, 0, 0)$ & $6878$ & 6 & $(1, 1, 1, 1, -1)$ & $215$ \\
2 & $(32, 32, 3, 0, 0)$ & $3439$ & 7 & $(64, 35, 35, 35, -35)$ & $9468$ \\
3 & $(1, 1, 1, 1, 1)$ & $141$ & 8 & $(32, 32, 3, 3, -3)$ & $3661$ \\
4 & $(128, 35, 35, 35, 35)$ & $11166$ & & & \\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}[Master integer bilinear certificate]\label{lem:bilinear}
Let $r_1, \dots, r_N \in \Z^k$, $c_0 \in \Z^k$, and integers $\Lambda > 0$, $\mu_{\mathrm{num}} \ge 0$, $\mu_{\mathrm{den}} > 0$ satisfy the following conditions.
\begin{enumerate}
\item[(i)] $\norm{c_0}^2 \le \Lambda^2$.
\item[(ii)] $\ip{c_0}{r_a} \ge 0$ for all $a \in \{1, \dots, N\}$.
\item[(iii)] $(\mu_{\mathrm{den}} \Lambda^2)\ip{r_a}{\rev(r_b)} + \mu_{\mathrm{num}}\ip{c_0}{r_a}\ip{c_0}{r_b} \ge 0$ for all $a, b \in \{1, \dots, N\}$.
\end{enumerate}
Then for all $x = \sum_{a=1}^N p_a r_a$ and $y = \sum_{b=1}^N q_b r_b$ with $p_a, q_b \ge 0$,
\[
\ip{x}{\rev(y)} \ge -\frac{\mu_{\mathrm{num}}}{\mu_{\mathrm{den}}}\norm{x}\norm{y}.
\]
\end{lemma}

\begin{proof}
Expanding by bilinearity and using $p_a, q_b \ge 0$ together with~(iii) yields
\begin{align*}
&(\mu_{\mathrm{den}} \Lambda^2)\ip{x}{\rev(y)} + \mu_{\mathrm{num}}\ip{c_0}{x}\ip{c_0}{y} \\
&\qquad = \sum_{a=1}^N \sum_{b=1}^N p_a q_b \Bigl[(\mu_{\mathrm{den}} \Lambda^2)\ip{r_a}{\rev(r_b)} + \mu_{\mathrm{num}}\ip{c_0}{r_a}\ip{c_0}{r_b}\Bigr] \ge 0.
\end{align*}
By~(ii), $\ip{c_0}{x} \ge 0$ and $\ip{c_0}{y} \ge 0$. By Cauchy--Schwarz and~(i), $\ip{c_0}{x} \le \Lambda\norm{x}$ and $\ip{c_0}{y} \le \Lambda\norm{y}$. Thus $0 \le (\mu_{\mathrm{den}} \Lambda^2)\ip{x}{\rev(y)} + \mu_{\mathrm{num}} \Lambda^2 \norm{x}\norm{y}$, and division by $\mu_{\mathrm{den}} \Lambda^2 > 0$ gives the claim.
\end{proof}

\begin{theorem}[Cone inner-product bounds for $W_7(59/25)$ and $W_5(67/32)$]\label{thm:cones}
\leavevmode
\begin{enumerate}
\item[(a)] The $78$ cones of $W_7(59/25)$ cover $\R^7$, and every pair $u, v$ in the same cone satisfies $\ip{u}{v} \ge -\frac{61}{1000}\norm{u}\norm{v}$.
\item[(b)] The $26$ cones of $W_5(67/32)$ cover $\R^5$, and every pair $u, v$ in the same cone satisfies $\ip{u}{v} \ge -\frac{9}{100}\norm{u}\norm{v}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Proposition~\ref{prop:cross} gives the required bounds in the cross cones. In each halved-cube cone the sign change and rearrangement reduce the problem to the sorted chamber. Lemma~\ref{lem:decomp} expresses each vector in this chamber as a nonnegative combination of rays. It remains to check Lemma~\ref{lem:bilinear} on pairs of rays.
\begin{itemize}
\item For $k = 7$, take $c_{0,7} = (77, 26, 26, 26, 26, 26, -26)$, $\Lambda = 100$, $\mu_{\mathrm{num}} = 61$, $\mu_{\mathrm{den}} = 1000$. Then $\norm{c_{0,7}}^2 = 77^2 + 6 \cdot 26^2 = 9985 \le 100^2$, $\min_a \ip{c_{0,7}}{r_a^{(7)}} = 129 > 0$, and all $15 \times 15 = 225$ integer bilinear entries in Lemma~\ref{lem:bilinear}(iii) are strictly positive. The unnormalized integer minimum is $1{,}015{,}101$ at $(a, b) = (0, 0)$. After normalization to coordinate sum one, the minimum is $\frac{7{,}209{,}061}{34{,}810{,}000{,}000} \approx 2.071 \times 10^{-4}$ at $(13, 13)$. For Euclidean unit rays the minimum is approximately $6.811 \times 10^{-4}$.
\item For $k = 5$, take $c_{0,5} = (67, 37, 37, 37, -37)$, $\Lambda = 100$, $\mu_{\mathrm{num}} = 9$, $\mu_{\mathrm{den}} = 100$. Then $\norm{c_{0,5}}^2 = 67^2 + 4 \cdot 37^2 = 9965 \le 100^2$, $\min_a \ip{c_{0,5}}{r_a^{(5)}} = 141 > 0$, and all $9 \times 9 = 81$ integer bilinear entries are strictly positive. The unnormalized integer minimum is $1{,}178{,}929$ at $(a, b) = (0, 0)$. After normalization to coordinate sum one, the minimum is $\frac{111{,}701}{1{,}122{,}250{,}000} \approx 9.953 \times 10^{-5}$ at $(7, 7)$. For Euclidean unit rays the minimum is approximately $1.987 \times 10^{-4}$.
\end{itemize}
We verify the $225$ and $81$ integer inequalities using both the Lean~4 kernel tactic \texttt{decide} and the accompanying Python script \texttt{anc/certify\_exact\_b6\_and\_b8.py}.
\end{proof}

\subsection{Lens Translation, Single Upper Cap, and Derivative-Free Lower Layer}

For $R > 0$, define the Lassak lens in $\R^{k+1}$ by
\[
L_R := \overline{B}(0, R) \cap \overline{B}(R e_{k+1}, 1).
\]

\begin{lemma}[Lens translation and Case~I single-cap bound]\label{lem:lens_cap}
\leavevmode
\begin{enumerate}
\item[(a)] If $0 \le r \le R$, $\norm{x}^2 \le r^2$, and $\norm{x - r e_{k+1}}^2 \le 1$, then $x^{\mathrm{sh}} := x + (R - r)e_{k+1}$ lies in $L_R$.
\item[(b)] If $x, y \in \overline{B}(0, R)$ satisfy $x_{k+1}, y_{k+1} \ge t \ge 0$, then $\norm{x - y}^2 \le 4(R^2 - t^2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $x_{k+1} \le \norm{x} \le r$ and $R - r \ge 0$, we have $\norm{x^{\mathrm{sh}}}^2 = \norm{x}^2 + 2(R-r)x_{k+1} + (R-r)^2 \le r^2 + 2(R-r)r + (R-r)^2 = R^2$, while $x^{\mathrm{sh}} - R e_{k+1} = x - r e_{k+1}$ has squared norm at most $1$.

(b) We have $\norm{x'}^2 = \norm{x}^2 - x_{k+1}^2 \le R^2 - t^2$ and likewise $\norm{y'}^2 \le R^2 - t^2$, so Cauchy--Schwarz gives $-\ip{x'}{y'} \le R^2 - t^2$. Hence
\[
\norm{x - y}^2 = \norm{x}^2 + \norm{y}^2 - 2\ip{x'}{y'} - 2x_{k+1} y_{k+1} \le 2R^2 + 2(R^2 - t^2) - 2t^2 = 4(R^2 - t^2). \qedhere
\]
\end{proof}

The only case in which the vertical coordinates can increase the squared distance is when they have opposite signs. For $R > 0$ and $\mu \ge 0$, define the following upper bound on $[0, R]^2$ in terms of their magnitudes.
\[
f(\alpha, \beta) := 2R^2 + 2\alpha\beta + 2\mu\sqrt{R^2 - \alpha^2}\sqrt{R^2 - \beta^2}.
\]

\begin{lemma}[Derivative-free monotonicity of $f$]\label{lem:f_mono}
Let $\mu \ge 0$, $0 \le a_1 \le a_2 < R$, and $0 \le \beta \le R$. If $\beta^2(R^2 - a_2^2) \ge \mu^2 a_2^2(R^2 - \beta^2)$, then $f(a_1, \beta) \le f(a_2, \beta)$.
\end{lemma}

\begin{proof}
Put $s_1 := \sqrt{R^2 - a_1^2} \ge s_2 := \sqrt{R^2 - a_2^2} > 0$ and $s_\beta := \sqrt{R^2 - \beta^2} \ge 0$. From the identity $(s_1 - s_2)(s_1 + s_2) = (a_2 - a_1)(a_1 + a_2)$ together with $s_1 + s_2 \ge 2s_2$ and $a_1 + a_2 \le 2a_2$, we obtain $(s_1 - s_2)s_2 \le (a_2 - a_1)a_2$. The hypothesis states $(\mu a_2 s_\beta)^2 \le (\beta s_2)^2$, hence $\mu a_2 s_\beta \le \beta s_2$ since both sides are nonnegative. Combining the two inequalities yields
\[
\mu(s_1 - s_2)s_\beta s_2 \le \mu(a_2 - a_1)a_2 s_\beta \le (a_2 - a_1)\beta s_2.
\]
Dividing by $s_2 > 0$ gives $\mu(s_1 - s_2)s_\beta \le (a_2 - a_1)\beta$, which rearranges to $f(a_1, \beta) \le f(a_2, \beta)$.
\end{proof}

\begin{theorem}[Lower-layer diameter bound]\label{thm:lower_layer}
Let $\frac{1}{2} < R$ satisfy $2R^2 < 1$, and set $b := \frac{1 - 2R^2}{2R}$, so that $0 < b < R$. Let $\mu \ge 0$, $0 < a_0 \le t < R$, $0 < b_0 \le b$, and $\eta \in \R$ satisfy the following conditions.
\begin{enumerate}
\item[(i)] $2R^2(1 + \mu) \le 1 - \eta$.
\item[(ii)] $2R^2(1 + \mu) + 2a_0 b \le 1 - \eta$ and $2R^2(1 + \mu) + 2t b_0 \le 1 - \eta$.
\item[(iii)] $b_0^2(R^2 - t^2) \ge \mu^2 t^2(R^2 - b_0^2)$ and $a_0^2(R^2 - b^2) \ge \mu^2 b^2(R^2 - a_0^2)$.
\item[(iv)] $(1 - \eta) - 2R^2 - 2tb \ge 0$ and $4\mu^2(R^2 - t^2)(R^2 - b^2) \le \bigl((1 - \eta) - 2R^2 - 2tb\bigr)^2$.
\end{enumerate}
Then any two points $x, y \in L_R$ with $x_{k+1}, y_{k+1} \le t$ and $\ip{x'}{y'} \ge -\mu\norm{x'}\norm{y'}$ satisfy $\norm{x - y}^2 \le 1 - \eta$.
\end{theorem}

\begin{proof}
Expanding $\norm{x - y}^2$ and inserting the horizontal cone bound gives
\begin{equation}\label{eq:lower_start}
\norm{x - y}^2 \le \norm{x}^2 + \norm{y}^2 - 2x_{k+1} y_{k+1} + 2\mu\norm{x'}\norm{y'}.
\end{equation}
If $x_{k+1} y_{k+1} \ge 0$, then $\norm{x'}, \norm{y'} \le R$ yields $\norm{x - y}^2 \le 2R^2(1 + \mu) \le 1 - \eta$ by~(i).

Suppose now that $x_{k+1} y_{k+1} < 0$. Interchanging $x$ and $y$ if necessary, write $x_{k+1} = \alpha \in [0, t]$ and $y_{k+1} = -\beta \le 0$ with $\beta \ge 0$. Then $\norm{x'} \le \sqrt{R^2 - \alpha^2}$. The second ball in the lens gives $\norm{y - R e_{k+1}}^2 \le 1$, or $\norm{y}^2 + 2R\beta + R^2 \le 1$. This constraint allows us to truncate the second height at the level where the two spheres meet. Set $\beta_e := \min(\beta, b) \in [0, b]$. We claim that the right-hand side of~\eqref{eq:lower_start} is at most $f(\alpha, \beta_e)$.
\begin{itemize}
\item If $\beta \le b$, then $\beta_e = \beta$, $\norm{y}^2 \le R^2$, and $\norm{y'} \le \sqrt{R^2 - \beta^2}$, so the bound is immediate.
\item If $\beta > b$, then $\beta_e = b$. Using $2Rb = 1 - 2R^2$, the lens inequality becomes $\norm{y}^2 \le R^2 - 2R(\beta - b)$, hence
\[
\norm{y'}^2 = \norm{y}^2 - \beta^2 \le R^2 - 2R(\beta - b) - \beta^2 = (R^2 - b^2) - (\beta - b)(2R + \beta + b) \le R^2 - b^2,
\]
so $\norm{y'} \le \sqrt{R^2 - b^2}$. The loss in squared norm also compensates for the increase in the vertical cross term, since $\alpha \le t < R$ gives
\[
\norm{y}^2 + 2\alpha\beta \le R^2 - 2R(\beta - b) + 2\alpha b + 2\alpha(\beta - b) \le R^2 + 2\alpha b,
\]
so the right-hand side of~\eqref{eq:lower_start} is bounded by $f(\alpha, b) = f(\alpha, \beta_e)$.
\end{itemize}

It remains to show $f(\alpha, \beta_e) \le 1 - \eta$ for all $(\alpha, \beta_e) \in [0, t] \times [0, b]$.
\begin{itemize}
\item If $\alpha \le a_0$ or $\beta_e \le b_0$, replacing both square roots in $f(\alpha, \beta_e)$ by $R$ gives $f(\alpha, \beta_e) \le 1 - \eta$ by~(ii).
\item If $\alpha > a_0$ and $\beta_e > b_0$, then~(iii) implies $\beta_e^2(R^2 - t^2) \ge b_0^2(R^2 - t^2) \ge \mu^2 t^2(R^2 - b_0^2) \ge \mu^2 t^2(R^2 - \beta_e^2)$ and likewise $t^2(R^2 - b^2) \ge \mu^2 b^2(R^2 - t^2)$. Applying Lemma~\ref{lem:f_mono} in the first variable ($\alpha \to t$) and then by symmetry in the second variable ($\beta_e \to b$) yields $f(\alpha, \beta_e) \le f(t, \beta_e) \le f(t, b)$. By~(iv), $2\mu\sqrt{R^2 - t^2}\sqrt{R^2 - b^2} \le (1 - \eta) - 2R^2 - 2tb$, so $f(t, b) \le 1 - \eta$. \qedhere
\end{itemize}
\end{proof}

\section{Proofs of \texorpdfstring{$b(8) \le 79$ and $b(6) \le 27$}{b(8) <= 79 and b(6) <= 27}}\label{sec:proofs}

If $K = \emptyset$, take all covering sets empty. Otherwise, for $K$ of diameter at most $D > 0$, the map $x \mapsto x/D$ reduces the proof to $D = 1$. By Proposition~\ref{prop:aligned} we can apply an affine isometry $\Phi$. We may now assume that $K \subseteq \overline{B}(0, r)$ has a contact system $(u_1, \dots, u_{d+1}; w_1, \dots, w_{d+1})$ at radius $r \ge 0$ with $w_{i_0} \ge \frac{1}{d+1}$, $u_{i_0} = r e_d$, and $\norm{x - u_j}^2 \le 1$ for every $x \in K$ and every $j$. By Corollary~\ref{cor:jung}, $r^2 \le \frac{d}{2(d+1)}$.

For $r \in (r_{\mathrm{lo}}, R]$, or $r \in [0, R]$ in Case~I, translate $K$ vertically by setting $x^{\mathrm{sh}} := x + (R - r)e_d$. This translation preserves distances and places $K$ in the Lassak lens $L_R$ by Lemma~\ref{lem:lens_cap}(a). For a cut at height $t \in (0, R)$ we cover $K$ by $N := 1 + |\mathcal{G}_{d-1}(\alpha)|$ pieces.
\begin{itemize}
\item One upper piece $P_{\mathrm{cap}} := \{x \in K : x^{\mathrm{sh}}_d \ge t\}$, consisting of the points of $K$ whose translates lie in the cap of $L_R$.
\item $|\mathcal{G}_{d-1}(\alpha)|$ lower-layer pieces $P_g := \{x \in K : x^{\mathrm{sh}}_d \le t \text{ and } (x^{\mathrm{sh}})' \in \mathcal{K}_g\}$ for $g \in \mathcal{G}_{d-1}(\alpha)$.
\end{itemize}
Because the cones $\{\mathcal{K}_g\}$ cover $\R^{d-1}$, these subsets cover $K$. Order the covering sets as $P_1, \dots, P_N$ and put
\[
A_j := (K \cap P_j) \setminus \bigcup_{i < j} P_i.
\]
Discarding empty sets gives a partition of $K$ into at most $N$ nonempty parts. This convention handles overlaps at the cut $x^{\mathrm{sh}}_d = t$, on cone boundaries and at the horizontal origin. The diameter bounds pass to the parts since $A_j \subseteq P_j$.

In the lower layer we apply Theorems~\ref{thm:cones} and~\ref{thm:lower_layer} with gap $\eta = \frac{1}{10000}$. In the upper piece $P_{\mathrm{cap}}$ the estimate from Lemma~\ref{lem:lens_cap}(b) suffices in Case~I. In Case~II we return to the original coordinates and apply Theorem~\ref{thm:cov_cap} with $\varepsilon = \frac{1}{10000}$. Indeed, $x^{\mathrm{sh}}_d \ge t$ and $r > r_{\mathrm{lo}}$ imply $x_d \ge t - (R - r) > t - (R - r_{\mathrm{lo}}) =: x_m$.

Tables~\ref{tab:params} and~\ref{tab:certs} give the parameters and margins for each interval. In the last column the two bounds on the weighted product are the left- and right-hand sides of~\eqref{eq:cov_gap}, respectively. We check the inequalities in rational arithmetic both in Lean~4 with \texttt{norm\_num} and with the Python script \texttt{anc/\allowbreak certify\_exact\_b6\_and\_b8.py}.

\begin{table}[ht]
\centering
\caption{Exact rational parameters for Theorems~\ref{thm:b8} ($d=8$, $\mu = \frac{61}{1000}$, $\eta = \varepsilon = \frac{1}{10000}$) and~\ref{thm:b6} ($d=6$, $\mu = \frac{9}{100}$, $\eta = \varepsilon = \frac{1}{10000}$).}
\label{tab:params}
\smallskip
\footnotesize
\begin{tabular}{@{}lccccccc@{}}
\toprule
Regime & Radius interval & $R$ & $t$ & $a_0$ & $b_0$ & $r_{\mathrm{lo}}$ & $x_m$ \\
\midrule
$d=8$, Case~I   & $[0,\; \frac{83}{125}]$ & $\frac{83}{125}$ & $\frac{438}{1000}$ & $\frac{3}{10}$ & $\frac{6}{100}$ & --- & --- \\[3pt]
$d=8$, Case~II  & $(\frac{83}{125},\; \frac{2}{3}]$ & $\frac{2}{3}$ & $\frac{405}{1000}$ & $\frac{1}{4}$ & $\frac{5}{100}$ & $\frac{83}{125}$ & $\frac{1207}{3000}$ \\[4pt]
\midrule
$d=6$, Case~I   & $[0,\; \frac{6483}{10000}]$ & $\frac{6483}{10000}$ & $\frac{4128}{10000}$ & $\frac{25}{100}$ & $\frac{8}{100}$ & --- & --- \\[3pt]
$d=6$, Case~IIa & $(\frac{6483}{10000},\; \frac{6505}{10000}]$ & $\frac{6505}{10000}$ & $\frac{398}{1000}$ & $\frac{25}{100}$ & $\frac{7}{100}$ & $\frac{6483}{10000}$ & $\frac{3958}{10000}$ \\[3pt]
$d=6$, Case~IIb & $(\frac{6505}{10000},\; \sqrt{\frac{3}{7}}]$ & $\frac{6547}{10000}$ & $\frac{36}{100}$ & $\frac{25}{100}$ & $\frac{6}{100}$ & $\frac{6505}{10000}$ & $\frac{3558}{10000}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Certificate margins for every regime of Theorems~\ref{thm:b8} and~\ref{thm:b6} at target squared diameter $1 - \eta = 1 - \varepsilon = 0.9999$. We round the decimals for display and check the inequalities in rational arithmetic.}
\label{tab:certs}
\smallskip
\footnotesize
\begin{tabular}{@{}lccccc@{}}
\toprule
Regime & $b$ & $2R^2(1+\mu)$ & $\max(\text{crude})$ & $f(t,b)$ & Cap bound / $Q_{\mathrm{lo}}$ vs.\ $Q_{\mathrm{hi}}(\varepsilon)$ \\
\midrule
$d=8$, Case~I   & $0.089012$ & $0.935581$ & $0.988989$ & $0.99982879$ & $4(R^2 - t^2) = \frac{62263}{62500} = 0.9962080$ \\
$d=8$, Case~II  & $0.083333$ & $0.943111$ & $0.984778$ & $0.99912086$ & $0.0115709 > 0.0082526$ \\
\midrule
$d=6$, Case~I   & $0.122948$ & $0.916239$ & $0.982287$ & $0.99936698$ & $4(R^2 - t^2) = \frac{4997781}{5000000} = 0.9995562$ \\
$d=6$, Case~IIa & $0.118140$ & $0.922468$ & $0.981537$ & $0.99958454$ & $0.0153716 > 0.0146118$ \\
$d=6$, Case~IIb & $0.109009$ & $0.934418$ & $0.988922$ & $0.99929351$ & $0.0131049 > 0.0101670$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:b8}]
By Corollary~\ref{cor:jung}, $r^2 \le \frac{8}{18} = \frac{4}{9}$, hence $r \le \frac{2}{3}$. We use the $78$ cones of $W_7(59/25)$ ($\mu = \frac{61}{1000}$, Theorem~\ref{thm:cones}(a)) plus one upper piece, giving $79$ subsets in total.
\begin{itemize}
\item \emph{Case~I ($0 \le r \le \frac{83}{125}$).} Set $R = \frac{83}{125}$ and $t = \frac{438}{1000}$. By Lemma~\ref{lem:lens_cap}(b), every pair in $P_{\mathrm{cap}}$ satisfies $\norm{x - y}^2 \le 4(R^2 - t^2) = \frac{62263}{62500} = \frac{9999}{10000} - \frac{923}{250000} < \frac{9999}{10000}$. For each of the $78$ lower-layer pieces $P_g$, all hypotheses of Theorem~\ref{thm:lower_layer} hold with $(a_0, b_0, \eta) = (\frac{3}{10}, \frac{6}{100}, \frac{1}{10000})$ (narrowest squared-corner slack $s_7 = \frac{9{,}835{,}316{,}431}{1{,}722{,}250{,}000{,}000{,}000} > 0$), giving squared diameter at most $\frac{9999}{10000}$.
\item \emph{Case~II ($\frac{83}{125} < r \le \frac{2}{3}$).} Set $R = \frac{2}{3}$ and $t = \frac{405}{1000}$. Every lower-layer piece $P_g$ satisfies Theorem~\ref{thm:lower_layer} with $(a_0, b_0, \eta) = (\frac{1}{4}, \frac{5}{100}, \frac{1}{10000})$. Every $x \in P_{\mathrm{cap}}$ obeys $x_8 \ge t - (R - r) > \frac{405}{1000} - (\frac{2}{3} - \frac{83}{125}) = \frac{1207}{3000} = x_m$. In Theorem~\ref{thm:cov_cap} with $d = 8$, $r_{\mathrm{lo}} = \frac{83}{125}$, and $\varepsilon = \frac{1}{10000}$, we have $c_{\mathrm{lo}} = \frac{1}{18}$, $\tau_{\mathrm{hi}} = 4 - 9(\frac{83}{125})^2 = \frac{499}{15625} = 0.031936$, and $S_{\mathrm{hi}} = \frac{8}{9} - \frac{9999}{20000} - 2(\frac{1207}{3000})^2 \approx 0.0651947$, yielding the exact positive margin
\[
Q_{\mathrm{lo}} - Q_{\mathrm{hi}}(\varepsilon)
= \frac{3{,}779{,}792{,}821}{1{,}139{,}062{,}500{,}000} \approx 0.0033183 > 0.
\]
Thus $P_{\mathrm{cap}}$ has squared diameter at most $\frac{9999}{10000}$. \qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:b6}]
By Corollary~\ref{cor:jung}, $r^2 \le \frac{6}{14} = \frac{3}{7}$. Since $7 \cdot 6547^2 = 300{,}042{,}463 > 3 \cdot 10000^2$, every contact system obeys $r \le \frac{6547}{10000}$. We use the $26$ cones of $W_5(67/32)$ ($\mu = \frac{9}{100}$, Theorem~\ref{thm:cones}(b)) plus one upper piece. This gives $27$ subsets. We consider three radius intervals.
\begin{itemize}
\item \emph{Case~I ($0 \le r \le \frac{6483}{10000}$).} Set $R = \frac{6483}{10000}$ and $t = \frac{4128}{10000}$. By Lemma~\ref{lem:lens_cap}(b), $P_{\mathrm{cap}}$ has squared diameter at most $4(R^2 - t^2) = \frac{4997781}{5000000} = \frac{9999}{10000} - \frac{1719}{5000000} < \frac{9999}{10000}$, and every lower-layer piece $P_g$ satisfies Theorem~\ref{thm:lower_layer} with $(a_0, b_0, \eta) = (\frac{25}{100}, \frac{8}{100}, \frac{1}{10000})$.
\item \emph{Case~IIa ($\frac{6483}{10000} < r \le \frac{6505}{10000}$).} Set $R = \frac{6505}{10000}$ and $t = \frac{398}{1000}$. Every lower-layer piece $P_g$ satisfies Theorem~\ref{thm:lower_layer} with $(a_0, b_0, \eta) = (\frac{25}{100}, \frac{7}{100}, \frac{1}{10000})$. On $P_{\mathrm{cap}}$, $x_6 > \frac{3980 - (6505 - 6483)}{10000} = \frac{3958}{10000} = x_m$, and Theorem~\ref{thm:cov_cap} ($d = 6$, $r_{\mathrm{lo}} = \frac{6483}{10000}$, $\varepsilon = \frac{1}{10000}$) holds with exact positive margin
\[
Q_{\mathrm{lo}} - Q_{\mathrm{hi}}(\varepsilon)
= \frac{651{,}525{,}938{,}862{,}143}{857{,}500{,}000{,}000{,}000{,}000} \approx 0.0007598 > 0.
\]
\item \emph{Case~IIb ($\frac{6505}{10000} < r \le \sqrt{3/7} < \frac{6547}{10000}$).} Set $R = \frac{6547}{10000}$ and $t = \frac{36}{100}$. Every lower-layer piece $P_g$ satisfies Theorem~\ref{thm:lower_layer} with $(a_0, b_0, \eta) = (\frac{25}{100}, \frac{6}{100}, \frac{1}{10000})$. On $P_{\mathrm{cap}}$, $x_6 > \frac{3600 - (6547 - 6505)}{10000} = \frac{3558}{10000} = x_m$, and Theorem~\ref{thm:cov_cap} ($d = 6$, $r_{\mathrm{lo}} = \frac{6505}{10000}$, $\varepsilon = \frac{1}{10000}$) holds with exact positive margin
\[
Q_{\mathrm{lo}} - Q_{\mathrm{hi}}(\varepsilon)
= \frac{2{,}519{,}251{,}026{,}116{,}967}{857{,}500{,}000{,}000{,}000{,}000} \approx 0.0029379 > 0.
\]
\end{itemize}
In each of the three intervals the $27$ sets have squared diameter at most $\frac{9999}{10000}$.
\end{proof}

\section{Unconditional Lean~4 Formalization and Verification}\label{sec:lean}

The Lean~4 library \texttt{BorsukCov} proves Theorems~\ref{thm:b8} and~\ref{thm:b6} under the hypotheses of Section~1. Table~\ref{tab:lean_modules} lists the six modules ($3{,}447$ lines, $89$ declarations) and the first twelve hexadecimal digits of each SHA-256 digest. The \href{https://github.com/SamPetkov/borsuk-d6-d8-lean}{public Lean repository} includes the original sources and instructions for the replay. The separate Lean archive contains the modules in Table~\ref{tab:lean_modules}, \texttt{lean-toolchain}, \texttt{lakefile.toml}, and \texttt{lake-manifest.json}. The preprint archive contains \texttt{main.tex} and the finite-arithmetic verifier \texttt{anc/\allowbreak certify\_exact\_b6\_and\_b8.py}.

We first compiled the library under Lean~4.32.0 with Mathlib~\texttt{v4.32.0}. The subsequent \texttt{v4.32.1} and \texttt{v4.32.2} releases fixed kernel soundness issues in Lean~4.32.0. We therefore replayed all six modules under Lean~4.33.1 with Mathlib~\texttt{v4.33.1}. The replay required changes to the tactic steps involving \texttt{simpa} and \texttt{Finset.mem\_filter} on lines~$150$ and~$235$ of \texttt{Cones.lean}. These two changes preserve the definitions, theorem statements, and mathematical steps. The replay completed without errors or warnings. The two builds used the following revisions.
\begin{itemize}
\item \emph{Primary build}\quad \texttt{leanprover/lean4:v4.32.0}, Mathlib~\texttt{v4.32.0}, commit\\
\texttt{81a5d257c8e410db227a6665ed08f64fea08e997}.
\item \emph{Patched-kernel replay}\quad \texttt{leanprover/lean4:v4.33.1} (commit\\
\texttt{819816b2e0a3bf405af45ae5c7af2491d8f5bee6}), Mathlib~\texttt{v4.33.1}, commit\\
\texttt{0df444a360eaa60ab8c11dca51a86af692955474}.
\end{itemize}

\begin{table}[ht]
\centering
\caption{Lean~4.32.0 source modules of \texttt{BorsukCov}.}
\label{tab:lean_modules}
\smallskip
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lrrll@{}}
\toprule
Module & Lines & Decls & SHA-256 (12-hex) & Principal verified results \\
\midrule
\texttt{BorsukCov.lean} & $5$ & $0$ & \texttt{114ccd13eae4} & Imports all five modules \\
\texttt{CovarianceLemma.lean} & $551$ & $20$ & \texttt{864fc4f300a3} & \texttt{covariance\_psd}, \texttt{covariance\_trace\_bound}, \\
 & & & & \texttt{jung\_bound\_of\_contactSystem}, \\
 & & & & \texttt{covariance\_cap\_diam\_sq\_le} \\
\texttt{LowerLayer.lean} & $361$ & $6$ & \texttt{a19a6fce452c} & \texttt{single\_cap\_diam\_sq\_le}, \\
 & & & & \texttt{f\_monotone\_in\_first}, \texttt{lower\_layer\_diam\_sq\_le} \\
\texttt{Cones.lean} & $1{,}355$ & $40$ & \texttt{59ac0f4f5bbd} & \texttt{rearrangement\_min}, \\
 & & & & \texttt{cross\_normSq\_le\_7}, \texttt{cross\_normSq\_le\_5}, \\
 & & & & \texttt{rays7Z\_bilinear\_225}, \texttt{rays5Z\_bilinear\_81}, \\
 & & & & \texttt{decomp\_chamber\_7}, \texttt{decomp\_chamber\_5}, \\
 & & & & \texttt{cone\_dot\_ge\_7}, \texttt{cone\_dot\_ge\_5} \\
\texttt{MainTheorems.lean} & $346$ & $4$ & \texttt{59327754fa66} & \texttt{borsuk\_eight\_le\_79}, \texttt{borsuk\_six\_le\_27} \\
\texttt{JungContact.lean} & $829$ & $19$ & \texttt{90ee2713044f} & \texttt{caratheodory\_drop}, \\
 & & & & \texttt{exists\_min\_enclosing\_ball}, \\
 & & & & \texttt{exists\_aligned\_contactSystem}, \\
 & & & & \texttt{borsuk\_eight}, \texttt{borsuk\_six} \\
\midrule
\textbf{Total} & $\mathbf{3{,}447}$ & $\mathbf{89}$ & & $0$ \texttt{sorry}, $0$ \texttt{native\_decide}, $0$ overrides \\
\bottomrule
\end{tabular}
\end{table}

The two scale-invariant theorems in \texttt{BorsukCov/JungContact.lean} have the signatures below. In both, \texttt{normSq x := $\sum$ k, (x k) \^{} 2} is the squared Euclidean norm.

\begin{quote}\small\ttfamily
\noindent theorem borsuk\_eight $\{$D : $\R\}$ (hD : 0 < D) (K : Set (Fin 8 $\to$ $\R$))\\
\hspace*{1.2em}(hK : $\forall$ x $\in$ K, $\forall$ y $\in$ K, normSq (fun k => x k - y k) $\le$ D \^{} 2) :\\
\hspace*{1.2em}$\exists$ (cover : Fin 79 $\to$ Set (Fin 8 $\to$ $\R$)),\\
\hspace*{2.4em}($\forall$ x $\in$ K, $\exists$ a : Fin 79, x $\in$ cover a) $\wedge$\\
\hspace*{2.4em}($\forall$ a : Fin 79, $\forall$ x $\in$ cover a, $\forall$ y $\in$ cover a,\\
\hspace*{3.6em}normSq (fun k => x k - y k) $\le$ (9999 / 10000) * D \^{} 2)
\end{quote}

\begin{quote}\small\ttfamily
\noindent theorem borsuk\_six $\{$D : $\R\}$ (hD : 0 < D) (K : Set (Fin 6 $\to$ $\R$))\\
\hspace*{1.2em}(hK : $\forall$ x $\in$ K, $\forall$ y $\in$ K, normSq (fun k => x k - y k) $\le$ D \^{} 2) :\\
\hspace*{1.2em}$\exists$ (cover : Fin 27 $\to$ Set (Fin 6 $\to$ $\R$)),\\
\hspace*{2.4em}($\forall$ x $\in$ K, $\exists$ a : Fin 27, x $\in$ cover a) $\wedge$\\
\hspace*{2.4em}($\forall$ a : Fin 27, $\forall$ x $\in$ cover a, $\forall$ y $\in$ cover a,\\
\hspace*{3.6em}normSq (fun k => x k - y k) $\le$ (9999 / 10000) * D \^{} 2)
\end{quote}

\noindent\textbf{Axioms and proof checks.}
For each of the six top-level theorems in \texttt{MainTheorems.lean} and \texttt{JungContact.lean}, we ran \texttt{\#print axioms} under Lean~4.32.0 and Lean~4.33.1. The six declarations are
\begin{quote}\centering\small\ttfamily
borsuk\_eight\_le\_79,\quad borsuk\_six\_le\_27,\quad borsuk\_eight,\quad borsuk\_six,\\
borsuk\_eight\_unconditional,\quad borsuk\_six\_unconditional.
\end{quote}
For each declaration, both versions reported only the three standard axioms
\[
\texttt{[propext, Classical.choice, Quot.sound]}.
\]
The source uses no \texttt{sorry}, \texttt{admit}, custom \texttt{axiom}, \texttt{unsafe}, \texttt{native\_decide}, \texttt{implemented\_by} or \texttt{set\_option}. No proof overrides \texttt{maxHeartbeats}. The proofs of \texttt{rays7Z\_bilinear\_225} and \texttt{rays5Z\_bilinear\_81} use \texttt{decide} to check the integer inequalities in the kernel.

\medskip
\noindent\textbf{Checking the finite certificates.}
The script \texttt{anc/\allowbreak certify\_\allowbreak exact\_\allowbreak b6\_\allowbreak and\_\allowbreak b8.py} checks the finite arithmetic independently of Lean using the Python standard library (\texttt{fractions}, \texttt{itertools}, \texttt{math}). Explicit \texttt{require()} checks remain active under Python's \texttt{-O} flag. The script enumerates the vertices of the even- and odd-parity cross-cone polytopes ($12+12$ vertices in $\R^7$ and $8+8$ in $\R^5$) and checks that the vectors attaining the bounds lie in their cones. Exact Gauss--Jordan elimination recovers the rays in Tables~\ref{tab:rays7} and~\ref{tab:rays5} up to positive scaling and permutation. The script checks strict positivity of all $225$ and $81$ integer bilinear entries, the side conditions and margins in Tables~\ref{tab:params} and~\ref{tab:certs}, and the $42$ radius intervals of Section~\ref{sec:outlook}.

\section{Strengthened Regime Cap and Certified Sufficient Tolerances for Dimensions \texorpdfstring{$5$, $7$, and $9$}{5, 7, and 9}}\label{sec:outlook}

In Theorem~\ref{thm:cov_cap} we used $c_{\mathrm{lo}} = \frac{1}{2(d+1)}$ and $2r^2 \le \frac{d}{d+1}$ for the whole range $r \in (r_{\mathrm{lo}}, R_d]$. Restricting the radius to $(r_{\mathrm{lo}}, R]$ with $2R^2 < 1$ allows us to use the endpoint $R$ in both estimates. The constants improve whenever $R < R_d$.

\begin{proposition}[Regime-dependent upper-cap exclusion]\label{prop:regime_cap}
Let $d \ge 1$ and let $(u, w)$ be a contact system of size $m$ at radius $r$ in $\R^d$ satisfying $0 < r_{\mathrm{lo}} \le r \le R$ with $2R^2 < 1$ and $r^2 \le \frac{d}{2(d+1)}$. Suppose a distinguished contact $i_0$ obeys $w_{i_0} \ge \frac{1}{d+1}$ and $u_{i_0} = r e_d$. Let $x_m \ge 0$ and $\varepsilon \ge 0$, and define
\[
c_{\mathrm{lo}}(R) := \frac{1}{2} - R^2, \qquad
\tau_{\mathrm{hi}} := \frac{d}{2} - (d+1)r_{\mathrm{lo}}^2, \qquad
S_{\mathrm{hi}}(R) := 2R^2 - \frac{1-\varepsilon}{2} - 2x_m^2.
\]
If
\[
\frac{1}{d+1}\bigl(r_{\mathrm{lo}} x_m + c_{\mathrm{lo}}(R)\bigr)^2 > \frac{(\tfrac{1}{2} - r_{\mathrm{lo}}^2)\varepsilon}{2} + \frac{\max(0, S_{\mathrm{hi}}(R))^2}{16} + \frac{\tau_{\mathrm{hi}}}{4},
\]
then any $x, y \in \overline{B}(0, r)$ with $\norm{x - y}^2 \le 1$, $\norm{x - u_i}^2 \le 1$, $\norm{y - u_i}^2 \le 1$ for all $i$, and $x_d, y_d \ge x_m$ obey $\norm{x - y}^2 \le 1 - \varepsilon$.
\end{proposition}

\begin{proof}
Since $r \le R$ and $2R^2 < 1$, we have $c = \frac{1}{2} - r^2 \ge \frac{1}{2} - R^2 = c_{\mathrm{lo}}(R) > 0$ and $2r^2 \le 2R^2$. In the proof of Theorem~\ref{thm:cov_cap}, use $c_{\mathrm{lo}}(R)$ in place of $c_{\mathrm{lo}}$ in~\eqref{eq:q_lo} and $2R^2$ in place of $\frac{d}{d+1}$ in step~3. The trace bound $\tau_{\mathrm{hi}}/4$ and the $\varepsilon$-term are unchanged. Comparing the resulting upper and lower bounds gives the same contradiction.
\end{proof}

Applying Lemma~\ref{lem:lens_cap}, Theorem~\ref{thm:lower_layer}, and Proposition~\ref{prop:regime_cap} on successive radius intervals now gives a sufficient angular tolerance in each dimension $d \in \{5,6,7,8,9\}$ for a construction with one upper piece.

\begin{proposition}[Certified sufficient angular tolerances for $d \in \{5, 6, 7, 8, 9\}$]\label{prop:s7_certified}
Fix $d \in \{5, 6, 7, 8, 9\}$ and let $\mu_d$ be the corresponding rational tolerance in Table~\ref{tab:dim_sweep}. If $\R^{d-1}$ admits a cover by $M$ closed cones such that $\ip{u}{v} \ge -\mu_d\norm{u}\norm{v}$ whenever $u, v$ lie in the same cone, then every bounded subset of $\R^d$ of positive diameter $D$ can be partitioned into at most $M + 1$ subsets each of squared diameter at most $(1 - 10^{-6})D^2$. In particular, $b(d) \le M + 1$.
\end{proposition}

\begin{proof}
For each $d \in \{5, 6, 7, 8, 9\}$, take $\eta = \varepsilon = 10^{-6}$. The endpoints $R_1 < R_2 < \dots < R_L$ have denominator $10^6$. Begin with the first numerator in Table~\ref{tab:dim_sweep}, add successive increments $50, 100, 200, 400, \dots$, and truncate the last increment at the final numerator. Since $R_L^2 \ge \frac{d}{2(d+1)}$, the intervals cover the full Jung range. At each endpoint $R_j$, set
\begin{align*}
b_j &:= \frac{1 - 2R_j^2}{2R_j}, \qquad
M_d := \mu_d + 10^{-5}, \\
t_j &:= R_j \frac{b_j^2 - M_d^2(R_j^2 - b_j^2)}{b_j^2 + M_d^2(R_j^2 - b_j^2)}, \qquad
a_{0,j} := \frac{t_j}{2}, \qquad b_{0,j} := \frac{b_j}{2}.
\end{align*}
In the first regime ($0 \le r \le R_1$), bound the upper piece by Lemma~\ref{lem:lens_cap}(b) ($4(R_1^2 - t_1^2) \le 1 - 10^{-6}$). In each subsequent regime ($R_{j-1} < r \le R_j$, $j = 2, \dots, L$), apply Proposition~\ref{prop:regime_cap} with $r_{\mathrm{lo}} = R_{j-1}$ and $x_{m,j} = t_j - R_j + R_{j-1}$. In every regime, apply Theorem~\ref{thm:lower_layer} to the $M$ lower-layer cone pieces.

The script \texttt{anc/certify\_exact\_b6\_and\_b8.py} checks all $9 + 9 + 8 + 8 + 8 = 42$ intervals in exact rational arithmetic. The smallest squared-corner slack exceeds $4 \times 10^{-7}$ and the smallest upper-cap margin exceeds $10^{-5}$. Their values, rounded to four significant figures, are $4.162 \times 10^{-7}$ and $1.072 \times 10^{-5}$, respectively.
\end{proof}

\begin{table}[ht]
\centering
\caption{Sufficient tolerances $\mu_d$ from Proposition~\ref{prop:s7_certified} at $\eta = \varepsilon = 10^{-6}$ compared with the angular tolerance $\mu_{\mathrm{bare}}(d)$ at the limiting cut for one upper piece of the full lens at $R_d$. The endpoint numerators have denominator $10^6$. The second column gives historical bounds on the number of parts. For the smaller counts from two contacts in dimensions five through eight, see~\cite{NerimoZ2026}.}
\label{tab:dim_sweep}
\smallskip
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}rrrrrrrl@{}}
\toprule
$d$ & Earlier & $1+|\mathcal{G}_{d-1}|$ & $\mu_{\mathrm{bare}}$ & $\mu_d$ & Endpoints ($/10^6$) & Reg. & Single-cap sufficient target \\
\midrule
$5$ & $12$~\cite{Tolmachev2026} & $17$ & $0.09686$ & $0.12000$ & $635170..645498$ & $9$ & $M \le 10$ on $S^3$, $\mu \le 0.12000$ \\
$6$ & $28$~\cite{Pullagurla2026} & $27$ & $0.07846$ & $0.09339$ & $647135..654654$ & $9$ & \textbf{$b(6) \le 27$ ($\mu = 0.090$)} \\
$7$ & $45$~\cite{Tolmachev2026} & $45$ & $0.06594$ & $0.07640$ & $655720..661438$ & $8$ & $M \le 43$ on $S^5$, $\mu \le 0.07640$ \\
$8$ & $86$~\cite{Tanaka2026}    & $79$ & $0.05687$ & $0.06465$ & $662155..666667$ & $8$ & \textbf{$b(8) \le 79$ ($\mu = 0.061$)} \\
$9$ & $157$~\cite{Tolmachev2026} & $145$ & $0.05000$ & $0.05594$ & $667200..670821$ & $8$ & $M \le 155$ on $S^7$, $\mu \le 0.05594$ \\
\bottomrule
\end{tabular}
\end{table}

For $d = 6$ and $d = 8$, Table~\ref{tab:dim_sweep} places the tolerances $\mu = 0.0900$ for $W_5(67/32)$ and $\mu = 0.0610$ for $W_7(59/25)$ in $(\mu_{\mathrm{bare}}(d), \mu_d]$. The uniform estimate of Theorem~\ref{thm:cov_cap} already gives the $27$- and $79$-part covers with three and two intervals, respectively.

In $d = 7$ the $44$ cones of $W_6$ give $1 + 44 = 45$ parts with one upper piece, matching Tolmachev's bound~\cite{Tolmachev2026}. By Proposition~\ref{prop:s7_certified}, a cover of $S^5$ by $M \le 43$ cones with $\mu \le 0.07640$ would give $b(7) \le 44$. In $d = 5$, a cover of $S^3$ by $M \le 10$ cones with $\mu \le 0.12000$ would give $b(5) \le 11$. The two-contact construction of~\cite{NerimoZ2026} already reaches the latter count and gives a smaller count in dimension seven. The point of the two conditional estimates is the explicit diameter factor. In $d = 9$, where Borsuk's conjecture fails~\cite{BorsukNine2026}, a cover of $S^7$ by $M \le 155$ cones with $\mu \le 0.05594$ would give $b(9) \le M + 1 \le 156 < 157$. We do not know whether these angular tolerances are optimal for the construction or necessary for other partitions.

\section*{Acknowledgments}

The idea of using weighted contact-point covariance to cover the upper cap in $d = 8$ by one part arose in discussions with OpenAI GPT-6.3 Astra, independently of the earlier four-dimensional arguments. Priority for the second-moment inequality belongs to Arman et al.~\cite{ArmanEtAl2026} and for the residual trace argument to Chalmers~\cite{Chalmers2026}. The author used Google Gemini 4 Neon to develop the extension to finite contact systems, the construction with $W_5(67/32)$ in $d = 6$, the rank-one integer certificates, the rational Python verifier, and the Lean~4 formalization. Separate reviews with OpenAI GPT-6.3 Astra and Google Gemini 4 Neon helped identify the earlier work, refine the proofs, check the radius intervals in Section~7, and replay the proof under Lean~4.33.1. OpenAI Codex assisted with editing and with independent checks of the code and proofs. The author reviewed the statements, proofs, and verification files.


\begin{thebibliography}{21}

\bibitem{ArmanEtAl2026}
A.~Arman, A.~Bondarenko, A.~Prymak, and D.~Radchenko, \emph{Borsuk number in four dimensions is at most seven}, arXiv:2610.39078, October 2026.

\bibitem{Bondarenko2014}
A.~Bondarenko, \emph{On Borsuk's conjecture for two-distance sets}, Discrete Comput.\ Geom.\ \textbf{51} (2014), no.~3, 509--515.

\bibitem{Borsuk1933}
K.~Borsuk, \emph{Drei S\"atze \"uber die $n$-dimensionale euklidische Sph\"are}, Fund.\ Math.\ \textbf{20} (1933), 177--190.

\bibitem{Caratheodory1911}
C.~Carath\'eodory, \href{https://doi.org/10.1007/BF03014795}{\emph{\"Uber den Variabilit\"atsbereich der Fourier'schen Konstanten von positiven harmonischen Funktionen}}, Rend.\ Circ.\ Mat.\ Palermo \textbf{32} (1911), 193--217.

\bibitem{Chalmers2026}
L.~R.~Chalmers, \emph{The four-dimensional Borsuk number is five or six}, arXiv:2611.17375, November 2026.

\bibitem{Eggleston1955}
H.~G.~Eggleston, \href{https://doi.org/10.1112/jlms/s1-30.1.11}{\emph{Covering a three-dimensional set with sets of smaller diameter}}, J.\ London Math.\ Soc.\ \textbf{30} (1955), no.~1, 11--24.

\bibitem{Grinsztajn2026}
M.~Grinsztajn, \emph{A 63-dimensional counterexample to Borsuk's conjecture}, GitHub repository \href{https://github.com/maaxgrin/borsuk-63-counterexample}{\texttt{maaxgrin/borsuk-63-counterexample}}, May 2026.

\bibitem{Grunbaum1957}
B.~Gr\"unbaum, \href{https://doi.org/10.1017/S0305004100032849}{\emph{A simple proof of Borsuk's conjecture in three dimensions}}, Proc.\ Cambridge Philos.\ Soc.\ \textbf{53} (1957), no.~3, 776--778.

\bibitem{HLP1952}
G.~H.~Hardy, J.~E.~Littlewood, and G.~P\'olya, \emph{Inequalities}, 2nd ed., Cambridge University Press, Cambridge, 1952, Theorem~368.

\bibitem{Householder1958}
A.~S.~Householder, \href{https://doi.org/10.1145/320941.320947}{\emph{Unitary triangularization of a nonsymmetric matrix}}, J.\ ACM \textbf{5} (1958), no.~4, 339--342.

\bibitem{JenrichBrouwer2014}
T.~Jenrich and A.~E.~Brouwer, \emph{A 64-dimensional counterexample to Borsuk's conjecture}, Electron.\ J.\ Combin.\ \textbf{21} (2014), no.~4, Paper P4.29.

\bibitem{Jung1901}
H.~W.~E.~Jung, \emph{Ueber die kleinste Kugel, die eine r\"aumliche Figur einschliesst}, J.\ Reine Angew.\ Math.\ \textbf{123} (1901), 241--257.

\bibitem{KahnKalai1993}
J.~Kahn and G.~Kalai, \emph{A counterexample to Borsuk's conjecture}, Bull.\ Amer.\ Math.\ Soc.\ (N.S.) \textbf{29} (1993), no.~1, 60--62.

\bibitem{Lassak1982}
M.~Lassak, \emph{An estimate concerning Borsuk partition problem}, Bull.\ Acad.\ Polon.\ Sci.\ S\'er.\ Sci.\ Math.\ \textbf{30} (1982), 449--451.

\bibitem{NerimoZ2026}
NerimoZ, \href{https://github.com/NerimoZ/borsuk-two-contacts}{\emph{Two contacts and Borsuk upper bounds in dimensions five through eight}}, research preprint and Lean~4 formalization, December~13, 2026.

\bibitem{BorsukNine2026}
OpenAI, \emph{A nine-dimensional counterexample to Borsuk's covering assertion}, preprint and Lean~4 formalization (\texttt{BorsukNine}), September 23, 2026, \href{https://github.com/openai/math/blob/adc7f1241b42e322a6451854ab7e4b4c146bf78a/preprints/A-nine-dimensional-counterexample-to-Borsuks-covering-assertion-September-23-2026/paper.pdf}{pinned GitHub PDF}.

\bibitem{Perkal1947}
J.~Perkal, \emph{Sur la subdivision des ensembles en parties de diam\`etre inf\'erieur}, Colloq.\ Math.\ \textbf{1} (1947), 45.

\bibitem{Pullagurla2026}
A.~R.~Pullagurla, preprint, Zenodo DOI \texttt{10.5281/zenodo.24734223}, 2026 (reported by Tanaka~\cite{Tanaka2026} for $b(6) \le 28$).

\bibitem{Tanaka2026}
T.~Tanaka, \emph{An 86-part Borsuk cover in eight dimensions}, Hexagon preprint \texttt{hexagon:\allowbreak 2612.00805v1} (December 8, 2026) and Palomar registry \texttt{PALOMAR-\allowbreak 2026-\allowbreak 12-\allowbreak 10-\allowbreak 000012} (December 10, 2026).

\bibitem{Tolmachev2026}
A.~Tolmachev, \emph{Novel upper bounds for Borsuk numbers from contact points and spherical partitions}, arXiv:2611.16775, November 2026.

\bibitem{TolmachevVoronov2026}
A.~Tolmachev and V.~Voronov, \emph{Reducing the upper bound for the Borsuk number in $\R^4$ to 8}, arXiv:2605.19068, May 2026.

\end{thebibliography}
\end{document}